\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in,a4paper]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[colorlinks,allcolors=blue]{hyperref}
\usepackage{url}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\pv}{\operatorname{pv}\!}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\cH}{\mathcal H}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\dbar}{\overline{\partial}}
\newcommand{\dd}{\,d}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Abs}[1]{\left\lvert #1\right\rvert}

\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}
\begin{document}
\title{A bounded-slope singularity for the two-phase Muskat problem on the whole plane}
\author{Kaiwen Jin\thanks{Email \texttt{yui.ui.siki@gmail.com}}}
\date{December 26, 2026}
\maketitle

\begin{abstract}
We give a negative answer to the bounded-slope continuation question
for the stable two-phase Muskat problem on the whole plane, with equal
viscosities and zero surface tension. For a smooth compactly supported
initial graph, the slope remains uniformly bounded up to a finite
singular time. Two points approach the origin with separation
proportional to the time remaining, yet the slopes there tend to
distinct limits. The proof constructs a
backward self-similar slope by a computer-assisted argument in a complex
strip. A localization argument in the curvature variable then produces
a single compactly supported initial height whose rescaled slope
approaches this profile locally.
\end{abstract}

\section{Introduction}
The two-phase Muskat problem describes the motion of the interface
between two immiscible fluids in a porous medium under Darcy's law.
Take two infinite regions of the plane separated by a graph $y=f(t,x)$,
with equal viscosities, the denser fluid below, and no surface tension.
After a positive rescaling of time the equation
\cite[Section 1.1]{CGSV}, \cite[(1.1)]{Matioc} is
\begin{equation}\label{eq:muskat}
 f_t(t,x)=\pv\int_\R
 \frac{h[f_x(t,x)-f_x(t,x-h)]}{h^2+[f(t,x)-f(t,x-h)]^2}\dd h,
 \qquad f(0,x)=f_0(x).
\end{equation}
We use symmetric cuts at zero and infinity. In this stable configuration
smooth Sobolev data give a unique local classical flow, analytic for
positive times \cite[Theorems 1.1 and 1.3]{Matioc}. A bound on the
$H^{7/4}$ norm suffices to continue it. A geometric question is whether
the interface can lose regularity while it remains a graph with
uniformly bounded slope.

Constantin, Gancedo, Shvydkoy and Vicol \cite[Section 1.3 and
Theorem 1.2]{CGSV} control the curvature for finite slopes under a
further assumption. There must be one bounded continuous nondecreasing
function $\omega$, vanishing at zero, such that
\[
 |f_x(t,x)-f_x(t,y)|\le\omega(|x-y|)
\]
throughout the interval. This allows arbitrarily large slopes.
They also discuss a conjectural well-posedness theory based on the
slope bound alone. The distinction matters at small scales. A dilation
of both spatial coordinates preserves the size of the slope while
compressing its oscillations into shorter intervals.

Overturning loses slope control \cite[Section 1.2]{CGSV}. In the
half-plane construction of Zlatoš \cite[Theorem 1.2]{Zlatos}, the
initial interface already touches an impermeable bottom.
The bottom introduces a reflected interaction absent from
\eqref{eq:muskat}. Zlatoš \cite[Section 1]{Zlatos} explicitly raises
the whole-plane question. In the formulation of \cite{AIM} one asks
whether, for every real $f_0\in\bigcap_{k\ge0}H^k(\R)$ and maximal
classical time $T_*<\infty$, the bound
$\sup_{0\le t<T_*}\norm{f_x(t)}_\infty<\infty$ implies classical
extension beyond $T_*$. We give a counterexample.

\begin{thm}\label{thm:main}
There is a real even $f_0\in C_c^\infty(\R)$ for which the unique
classical solution of \eqref{eq:muskat} in the smooth Sobolev class
has maximal time $T=1/c$, where $c=0.0255734100417532723$.
It is smooth at positive times and satisfies
\[
 f\in C([0,T),H^k(\R))\quad(k=0,1,\ldots),\qquad
 \sup_{0\le t<T}\norm{f_x(t)}_\infty<\infty .
\]
Writing $\ell=1-t/T$, there are distinct $X_1,X_2\in\R$ such that
the two limits $\lim_{t\uparrow T}f_x(t,\ell X_j)$, $j=1,2$,
exist and differ. For some $X_0\in\R$,
$\lim_{t\uparrow T}\ell f_{xx}(t,\ell X_0)$ exists and is nonzero.
\end{thm}

The datum belongs to every required Sobolev space. The two paths meet
at $(T,0)$, excluding an extension even with a jointly continuous
spatial derivative there. They also show exactly how a common modulus
fails. Since the slope stays bounded, the geometric curvature diverges
in magnitude along the third path. The theorem concerns continuation
of smooth data. It gives neither a threshold for overturning nor a
claim of stability under arbitrary perturbations of the datum.

\paragraph{How the singularity forms.}
We seek a slope that depends on space and time through $x/\ell$.
Self-similarity also occurs in the forward smoothing of small corners
constructed by García-Juárez, Gómez-Serrano, Nguyen and Pausader
\cite[Theorem 1.1]{Corners}. Here the scale shrinks as time increases.
We construct a stationary slope in the shrinking coordinates, with
nonzero opposite limits at infinity. To prove existence we use a
finite trigonometric approximation in a transformed coordinate. A
small residual on a grid would leave open both the behavior between
nodes and invertibility on the full function space. Analytic continuation
controls the residual, and estimates on two horizontal lines exclude
approximate null vectors. A boundary argument gives surjectivity.

The profile itself has a height growing at infinity. Cutting off the
slope changes it by order one there, and even the leading coefficient
of the equation can change by order one. Instead we measure the
derivative of the slope error. Dilation and diffusion damp this error
up to a term confined to a bounded interval. In the linear limit
only finitely many directions can obstruct the decay we need.
A degree argument chooses the initial corrections in those directions
for all successive time intervals at once. The resulting solution
approaches the profile on every bounded interval in the shrinking
coordinates.

Section~\ref{sec:flow} gives the slope equation. Section~\ref{sec:local}
proves the theorem assuming the profile estimates. Sections~\ref{sec:strip},
\ref{sec:residual} and \ref{sec:inverse} construct the profile, with
the finite calculations in Appendix~\ref{sec:arith}.

\paragraph{Conventions.}
Spatial norms are on $\R$ unless specified. We use real spaces unless
complexifying, and smooth representatives for pointwise derivatives.
Write $\widehat w(\xi)=\int\e^{-\ii x\xi}w(x)\dd x$ and
$\norm w_{H^s}=(2\pi)^{-1/2}\norm{(1+|\xi|^2)^{s/2}\widehat w}_2$.
The Hilbert transform $H$ has multiplier $-\ii\sgn\xi$ and
$\Lambda=H\partial_x$ has multiplier $|\xi|$. Primes on spatial
functions denote differentiation in the indicated coordinate.
\section{The equation for a shrinking graph}\label{sec:flow}

\subsection{Analytic conventions and elementary estimates}\label{sec:tools}
We use the integration, Hilbert space and Fourier results of
\cite[3.31, 5.28, 5.32, 6.69, 7.9, 7.14, 7.24, 8.11, 8.47, 8.63, 8.67,
11.30, 11.76, 11.87(a)]{Axler}, changing frequency by $\xi=2\pi t$
from the cycles convention. We recall some details to fix in particular
the constants in the slope equation.

\paragraph{Translation and approximation.}
Translation by $h$, acting by $w(x-h)$, has multiplier $\e^{-\ii h\xi}$,
first by substitution and then by truncation in $L^2$. The derivative
has multiplier $\ii\xi$ by integration by parts on tests or by dominated
convergence of difference quotients when $\xi\widehat w\in L^2$.
If $\widehat w\in L^1$ for $w\in L^2$, the inverse integral equals $w$
almost everywhere. Truncate in frequency and pair with $L^1\cap L^2$
functions supported on any fixed bounded interval, using Plancherel.
Frequency truncation thus gives smooth approximants of all Sobolev
orders converging in $H^s$ for data in $H^s$. Smooth spatial cutoffs
at radius $R$, obtained by dilating a fixed cutoff equal to one on
$[-1,1]$ and zero off $[-2,2]$, then approximate these in any fixed
integer order $k\ge\max(s,0)$ by Leibniz' rule and the $L^2$ tails.
One can use even cutoffs throughout, built for example from
$\exp(-1/x)$ on $x>0$ extended by zero.

\paragraph{Interpolation and difference estimates.}
Hölder's inequality on the Fourier side gives interpolation between
Sobolev orders. Splitting frequencies at a fixed threshold bounds an
intermediate norm by an arbitrarily small multiple of the higher norm
plus a constant times the lower one. Cauchy--Schwarz with the reciprocal
weight gives $H^s\subset C_b$ for $s>1/2$, and the bound
$|\e^{\ii h\xi}-1|\le 2\min(1,|h\xi|)^\theta$ gives $\theta$-Hölder
continuity if $0<\theta\le1$ and $s>1/2+\theta$. In $H^1$ the endpoint
$\theta=1/2$ follows by integrating the derivative and using
Cauchy--Schwarz, first for smooth functions. The translation difference
in $L^2$ costs at most $2|h|^\theta\norm{\Lambda^\theta w}_2$.

Pair the two signs of $h$ in the truncated kernel $1/h$. The multiplier
$-2\ii\int\sin(\xi h)\dd h/h$ over the positive cut interval is uniformly
bounded and tends to $-\ii\pi\sgn\xi$. Indeed, introducing
$\exp(-\eps h)$ in the integral over the positive half-line gives
$\arctan(\xi/\eps)$ by differentiation in $\xi$, and integration by parts
in $|\xi|h$ bounds the tails uniformly in $\eps\ge0$. Thus $H$ has
principal value kernel $1/(\pi h)$ in $L^2$, also pointwise for smooth
$H^1$ data by local subtraction and Cauchy--Schwarz at infinity.
Integration by parts in $h$ gives
\begin{align}
 \pv\int_\R\frac{w(x)-w(x-h)}{h^2}\dd h
   &=\pi H w'(x)=\pi\Lambda w(x),\label{eq:pv}\\
 \iint_{\R^2}\frac{|w(x)-w(x-h)|^2}{h^2}\dd x\dd h
   &=2\pi\norm{\Lambda^{1/2}w}_2^2.\label{eq:half}
\end{align}
In \eqref{eq:pv} it suffices that $w$ be smooth bounded with $w'\in H^1$,
since the constant terms at the inner cuts cancel. In \eqref{eq:half}
take $w\in H^{1/2}$ and use Plancherel and Tonelli with
$\int(1-\cos(\xi h))\dd h/h^2=\pi|\xi|$ by the same integration by parts.
Splitting the difference of a product and using a bound $C\min(1,|h|)$
for the coefficient difference proves that bounded Lipschitz functions
multiply $H^{1/2}$ boundedly, hence also $H^{-1/2}$ by duality with
the Fourier weights. Applying this to the function and its derivative
gives the smooth cutoff bound on $H^{3/2}$.

\subsection{Classical solutions and a continuation bound}\label{sec:classical}
In \cite[(1.1), Theorems 1.1 and 1.3]{Matioc} take $s_0=7/4$,
zero surface tension and $\Delta\rho\, k/(2\pi\mu)=1$ with positive
permeability $k$, viscosity $\mu$ and gravity times density difference
$\Delta\rho$. Dividing numerator and denominator by the separation
squared gives precisely \eqref{eq:muskat}. For smooth compact initial
heights we have a unique maximal classical solution, continuous into
$H^{7/4}$, a continuous semiflow there, and for positive times
analyticity in space and time and into every $H^k$. Bounded $H^{7/4}$
norm prevents a finite maximal endpoint. Reflection $x\mapsto -x$
preserves the equation by changing the sign of the integration variable,
so even data remain even.

On any closed initial time interval inside the lifetime, the $H^{7/4}$
bound gives continuity of the slope in the supremum norm and a common
spatial modulus $C\min(1,|h|^{1/8})$ since $3/4>1/2+1/8$.
Thus \cite[Theorem 1.2]{CGSV} gives continuity in $H^k$ up to the
initial time for every integer $k\ge3$. The modulus here may depend
on the interval. The equation holds pointwise with velocity continuous
up to time zero. Near zero use the second derivative bound. For $|h|>1$
subtract the odd term $f_x(x)/h$, use
$|f(x)-f(x-h)|\le2\norm f_\infty$ and apply Cauchy--Schwarz to
$f_x(x-h)/h$. Truncation gives continuity in space and passage to the
initial time using the Sobolev continuity. Integration in time then gives
the right derivative there.

Write $p=f_x$ and
\[
 q=q_h[p](x)=\frac{f(x)-f(x-h)}h=\int_0^1 p(x-ah)\dd a.
\]
The velocity integrand is $\partial_x\arctan q$. Pairing with $f$ gives
\begin{equation}\label{eq:log}
 -\frac{d}{dt}\norm f_2^2=2\pv\iint p(x)\arctan q\dd x\dd h
 =\iint\log(1+q^2)\dd x\dd h.
\end{equation}
Indeed, the velocity converges in $L^2$ under symmetric cuts. At zero the
difference quotient costs at most $\norm{p'}_2$, and at infinity removing
the Hilbert integral and $p(x)/h$ leaves an $O(|h|^{-3})$ tail in $L^2$.
For fixed $h$ replace $p(x)$ by $p(x-h)$ in the pairing. The difference
times $\arctan q$ is $h\partial_x B(q)$ with
$B(q)=\int_0^q\arctan z\dd z$, of integral zero by cutoffs since
$0\le B(q)\le q^2/2$. Now $p(x-h)=q+h\partial_h q$, so
\[
 p(x-h)\arctan q=\partial_h(hB(q))+\tfrac12\log(1+q^2).
\]
The bound $\norm q_2\le\min(\norm p_2,2\norm f_2/|h|)$ removes the
boundary terms and proves integrability. This proves \eqref{eq:log}
at positive times and its integrated form from time zero by continuity.
In particular, a uniform bound on $\norm{f_{xx}}_2$ up to a finite
endpoint controls $H^2$ by the Fourier weights, hence precludes maximality.

\subsection{Differentiation with one point fixed}\label{sec:slope}
Set $K(q)=(1+q^2)^{-1}$ and $d=d_h p=p(x)-q$. Define
\begin{align}
 V(p)&=\pv\int K(q)\frac{\dd h}h,\qquad
 J(p,q)=-2dK(q)+d^2 K'(q),\label{eq:V}\\
 G(p)&=V(p)p'+\pv\int J(p(x),q)\frac{\dd h}{h^2}.\label{eq:G}
\end{align}
We will also use these expressions for smooth bounded odd slopes $P$
with $P^{(j)}=O((1+|x|)^{-2})$ for $1\le j\le5$. Their heights need
not decay. Near zero subtract $K(p)$ in $V$. At infinity, reflection
of an even primitive gives
$|q_h+q_{-h}|\le2\norm p_\infty|x|/|h|$ for odd $p$, so the paired
integral converges by evenness of $K$. As $h\to0$ we have
$q=p-hp'/2+O(h^2)$, and the two local poles in $G$ cancel.

Put $y=x-h$. Subtract $\partial_y\arctan q$ from the velocity integrand,
replacing $p(y)$ by $q$. The integrated derivative contributes endpoint
terms tending to zero for a decaying height and to a constant independent
of $x$ for the profile height, since both limiting slopes exist.
At fixed $y$, $\partial_x q=d/h$. Differentiating $dK(q)/h$ thus gives
the combined integrand in \eqref{eq:G}. For the profile take the
difference of velocities at $x$ and $0$ with $|y|\le R$. The derivative
integrals converge uniformly for bounded $x$ by local cancellation, the
paired estimate for $V$ and the $O(|h|^{-2})$ remainder at infinity.
Changing the symmetric far cuts from $y$ to $h$ costs $O((1+|x|)/R)$.
The velocity difference converges by integration of its derivative and
the common endpoint limits. The secant average gives smooth extension
at $y=x$. We obtain $p_t=G(p)$ for the physical solution and derivative
$G(P)$ of the subtracted profile velocity.

Separating the first-order terms gives
\begin{align}
 G(p)&=V(p)p'-\pi K(p)H p'+Q(p),\label{eq:split}\\
 Q(p)&=\int d^2 A(p,q)\frac{\dd h}{h^2},\qquad
 A(p,q)=2\int_0^1 K'(q+a(p-q))\dd a+K'(q).\notag
\end{align}
In $-2dK(q)$ add and subtract $-2dK(p)$ and use
$2\pv\int d\dd h/h^2=\pi H p'$ by \eqref{eq:pv} and $\int_0^1 2a\dd a=1$.
The uniform symmetric Taylor bound near zero and bounded tails justify
averaging in $a$ under this principal value. The factor $d^2$ will allow
us to estimate $Q$ without a sign condition on its kernel.

\subsection{Rescaling and the profile}\label{sec:rescale}
For $c>0$ let
\[
 \ell=1-ct=\e^{-cs},\qquad dt/ds=\ell,\qquad p(s,x)=f_x(t,\ell x).
\]
Using physical separation $\ell h$ preserves $q,V$ and contributes the
factor $1/\ell$ to $G$, including the derivative in its first term. Thus
\begin{equation}\label{eq:scale}
 p_s=G(p)-cxp'.
\end{equation}
One can restart at $s_0$ with height $f(t(s_0),\ell(s_0)x)/\ell(s_0)$
and physical time increment $\ell(s_0)t$ by the same substitution.
This height belongs to all $H^k$ and the smooth flow conclusions apply.
On finite $s$-intervals $\ell$ stays bounded below by a positive number.

\begin{prop}\label{prop:profile}
For $c=0.0255734100417532723$ there exists a nonzero smooth bounded
real odd function $P$ on $\R$ such that
\begin{equation}\label{eq:profile}
 G(P)=cxP',\qquad |P^{(j)}(x)|\le C_j(1+|x|)^{-2},\quad 1\le j\le5.
\end{equation}
\end{prop}
We prove Proposition~\ref{prop:profile} starting in
Section~\ref{sec:strip}. We first explain how these real estimates alone
give the initial height in Theorem~\ref{thm:main}.
\section{Localization of the profile}\label{sec:local}

A profile as in \eqref{eq:profile} may approach different nonzero slopes
at the two ends of the line. Cutting off its slope can therefore cause
a large error in supremum norm. The derivative of the error can be made
small, and the odd symmetry then controls the slope near the origin.
We work in that derivative norm, leaving finitely many directions to be
chosen by degree.

\subsection{An estimate with a local error}\label{sec:energy}
Assume \eqref{eq:profile} with any $c>0$ and $P$ as in the proposition.
In rescaled coordinates set
\[
 v=p-P,\qquad r=v',\qquad X=H^1_{\rm even}(\R),\qquad
 M=\norm r_X,\qquad D=\norm{\Lambda^{1/2}r}_X.
\]
Here and in the projection estimates below, an unmarked vector norm
is the norm of $X$. We write $[\,\cdot\,]_{1/2}$ for the spatial
Hölder seminorm of exponent $1/2$. Use even heights, so $v(s,0)=0$. Fix $B>3\norm P_\infty+4$ and
assume $\norm p_\infty\le B$, $M\le1$. Constants may depend on $B,P,c$.

\begin{lem}\label{lem:energy}
There are $a,b>0$ and the indicator $\chi$ of a bounded interval such
that for sufficiently small $M$,
\begin{align}
 (M^2)'&\le-2a M^2-bD^2+C\norm{\chi r}_2^2,\label{eq:energy}\\
 |(\partial_s+(cx-V(p))\partial_x)v|&\le CM.\label{eq:char}
\end{align}
The first inequality holds in integrated form on smooth solution intervals.
\end{lem}

\begin{proof}
Write $\Delta$ for the difference of expressions evaluated at $p$ and
$P$. With $r_j=\partial_x^j r$ for $j=0,1$, write
\begin{equation}\label{eq:rj}
 \partial_s r_j=-c(x\partial_x+j+1)r_j+V(p)r_j'-\pi K(p)\Lambda r_j+E_j .
\end{equation}
Here $E_j$ contains the remaining terms in $\partial_x^{j+1}\Delta G$.
We show that for every $\eta>0$, for $M$ sufficiently small,
\begin{equation}\label{eq:err}
 \norm{E_j}_2\le \eta(M+D)+C_\eta\norm{\chi_\eta r}_2
\end{equation}
with $\chi_\eta$ the indicator of a bounded interval.
This permits changes of order one in the leading diffusion coefficient
far from the origin.

\paragraph{Local and far estimates.}
Put $W=1+|x|$ in this proof. On each half-line
$|P(x)-P(\pm\infty)|\le C/W$.
For $i=1,2,3$, $|H P^{(i)}|\le C/W$, improved for $i=2,3$ to
$CW^{-2}\log(2W)$. Indeed, pair up to distance one, use decay up to
$W/2$ and the $L^1$ bound farther away. For the improvement subtract
$1/x$ from $1/(x-y)$ in the far region using zero mean. For
$|y|\le |x|/2$ the difference costs at most $2|y|/x^2$. Otherwise
use the $L^1$ tail and the distance bound. The subtracted term over
the omitted region costs $O(W^{-2})$ for large $|x|$.

We use repeatedly
\begin{align*}
 |v(x)|&\le M\sqrt{|x|},&
 |v(x)-v(x-h)|&\le CM\min(|h|,\sqrt{|h|}),\\
 \norm r_\infty+[r]_{1/2}&\le CM,&
 \norm{r'(\cdot-z)-r'}_2&\le C|z|^{1/2}D,\\
 \norm{d_h v}_2&\le |h|M,&
 \norm{d_h P}_2&\le C\sqrt{|h|}\quad (|h|\ge1).
\end{align*}
For the last bound the square of an increment of $P$ is at most
$2\norm P_\infty$ times its absolute value, whose integral is at most
$|h|\norm{P'}_1$ by Fubini. For bounded $h$ and bounded $x$, the
$L^2$ norms of $r,r'$ and supremum of $r$ on an enlarged interval are
controlled by the local $H^1$ norm. By a smooth cutoff and the interpolation
of Section~\ref{sec:tools} this costs
$\eps(M+D)+C_{\eps,I}\norm{\mathbf1_I r}_2$ for a still larger bounded
interval $I$. We refer to this as local interpolation. Include zero in
$I$ to control $v$ by integration. All scalar coefficients and their
derivatives used below are bounded on the slope range. For their
differences one also has the mean-value bound $CM(\sqrt W+\sqrt{|h|})$.

\paragraph{The drift and its first derivative.}
Symmetric pairing gives
\begin{equation}\label{eq:drift}
 |V(p)|\le C\log(2W),\qquad |\Delta V|\le CM\sqrt W\log(2W).
\end{equation}
For $|h|<1$ subtract the value at zero, and for $1<|h|<2W$ use the
coefficient bounds directly. For $|h|\ge2W$ the paired numerators
are bounded by $CW/|h|$ and $CMW/\sqrt{|h|}$, respectively. For the
second, differentiate the pair along the segment from $P$ to $p$.
Reflection of the primitives gives
$|q_h[v]+q_{-h}[v]|\le CMW/\sqrt{|h|}$, and $K'$ is odd.
At bounded $x$ the small and large tails can thus be removed with an
arbitrarily small cost times $M$, leaving local interpolation.

One also has
\begin{equation}\label{eq:outer}
 \norm{V'(p)}_\infty\le C,\qquad
 \lim_{R\to\infty}\limsup_{M\to0}\ \sup_{|x|>R}|V'(p)|=0,\qquad
 |\Delta V'|\le CM\sqrt W .
\end{equation}
At small $h$ subtract $K'(p)p'$ from $K'(q)q'$, gaining $|h|^{1/2}$.
For the difference the gain has coefficient $CM\sqrt W$ by the bounds
on $r$ and the scalar coefficients. At infinity
$q'=(p(x)-p(x-h))/h=O(1/|h|)$ and $|\Delta q'|\le M/\sqrt{|h|}$.
On fixed intermediate $h$ ranges $p'$ tends uniformly to zero in the
outer limit of \eqref{eq:outer}. In particular, $\Delta V,\Delta V'$
times the base derivatives of positive order here satisfy \eqref{eq:err}
by their small $L^2$ tails and local interpolation after truncation.
Terms with $V'(p)$ times $r_j$ use \eqref{eq:outer} and local interpolation.

\paragraph{The second drift derivative.}
For $j=1$ it remains to estimate
\[
 \Delta(V''p')=\Delta V''\,P'+V''(P)r+\Delta V''\,r .
\]
The middle term satisfies \eqref{eq:err}, since $V''(P)$ is bounded
and vanishes at infinity by the argument for $V'$. Use
\[
 V''(p)=\pv\int\big[K'(q)q''+K''(q)(q')^2\big]\frac{\dd h}h .
\]
For $|h|\le \rho<1$ subtract the bracket at zero. The $L^2$ norm of
the difference $\Delta$ of the subtracted expressions divided by
$|h|$ is at most $C(M+D)|h|^{-1/2}$. Indeed the only second derivative
of $v$ is averaged $r'$, whose subtraction uses the translation estimate
above. For derivatives on the base use $CM\sqrt W$ for coefficient
differences and $CW^{-2}$ for base derivatives. More explicitly, for
each smooth coefficient $k$,
\[
 |\Delta(k(q)-k(p))|\le
 C\big(|d_h v|+|d_hP|(|v|+|q_h[v]|)\big)
\]
by integrating $k'$. First differences use $|d_hv|\le CM|h|$ and
those of $q'$ use the $H^1$ bound on $r$.

For $|h|>R>1$, $\norm{\Delta q''}_2\le 2M/|h|$,
$\norm{\Delta q'}_2\le M$ and $\norm{q'}_\infty\le2B/|h|$.
A coefficient difference times $q_h[P]''$ costs at most
$CM/\sqrt{|h|}$ in $L^2$ by the formula
$(P'-P'(\cdot-h))/h$ and the weighted base bound. For $(q_h[P]')^2$
use $\norm{\sqrt W q_h[P]'}_2\le C\sqrt{|h|}$ by translating and
averaging $P'$. This gives the same cost before division by $h$.
Consequently $\norm{\Delta V''}_2\le C(M+D)$.
For the product with $P'$ discard both tails, cut off in $x$ by decay
of $P'$ and use local interpolation. Multiplication by $r$ instead
gains the small factor $CM$.

\paragraph{Hilbert terms.}
Besides $\Delta K\,H P^{(j+2)}$, the remainders come from the differences of
\[
 K_x H p',\qquad 2K_x H p'',\qquad K_{xx}H p',\qquad
 K_x=K'(p)p',\quad K_{xx}=K''(p)(p')^2+K'(p)p''.
\]
Use the base decay above, the $L^2$ isometry of $H$ and
$\norm{Hr}_\infty\le CM$. A single $r'$ or $H r'$ is multiplied by
a base coefficient vanishing at infinity or an $O(M)$ coefficient.
On bounded intervals the tail of a Hilbert transform of $r$ or $r'$
beyond distance $R$ costs at most $CM/\sqrt R$ pointwise by
Cauchy--Schwarz. Apply local interpolation to the remaining localized
functions using the $L^2$ bound of $H$. Differences of $K$ or its
scalar derivatives times base derivatives cost $CM\sqrt W$ times the
latter. Terms with only $r$ or $Hr$ and base factors localize in the
same way. This proves \eqref{eq:err} for these terms.
\paragraph{The quadratic remainder.}
Recall from \eqref{eq:split} that $Q$ has numerator $d^2 A(p(x),q)$,
with bounded scalar derivatives of $A$ on the slope range.
The first two spatial derivatives of this numerator are
\[
 2dd'A+d^2A_x,\qquad
 2((d')^2+dd'')A+4dd'A_x+d^2 A_{xx}.
\]
For $|h|\le\rho$ the bounds, up to fixed constants, are
\[
\begin{array}{c|cc}
 &p&\Delta\\\hline
 \norm d_\infty&|h|&M|h|\\
 \norm{d'}_2&|h|&M|h|\\
 \norm{d'}_\infty&\sqrt{|h|}&M\sqrt{|h|}\\
 \norm{d''}_2&|h|+\sqrt{|h|}D&\sqrt{|h|}D
\end{array}
\]
by the increment bounds. Use bounded $p'$ for $A_x$ and $L^2$ control
from $p'',q'',p',q'$ for $A_{xx}$. Coefficient differences multiplying
base terms use the weighted base estimate as above. Thus after division
by $h^2$ each differentiated difference has $L^2$ norm at most
$C(M+D)|h|^{-1/2}$.

For $|h|>R$ use $|d|\le2B$, $|\Delta d|\le M\sqrt{|h|}$,
$\norm{d'}_\infty\le C$ and $L^2$ control of $d',d'',A_x,A_{xx}$
with factors $M$ for derivatives of the perturbation. A scalar
coefficient difference times a base derivative of $p$ or $q$ costs
$CM\sqrt{|h|}$ in $L^2$, since translating a base derivative by at most
$|h|$ gives $\sqrt W$-weighted norm at most $C\sqrt{|h|}$. The resulting
bound is $CM|h|^{-3/2}$ after division.

For $\rho\le |h|\le R$ use local interpolation on bounded intervals.
Outside a large interval, terms after subtraction have two perturbation
factors with one small in $L^\infty$, a vanishing base derivative or
$d_hP$, or a coefficient difference times base derivatives with small
weighted tails. In particular the highest derivatives in $\Delta d''$
and $\Delta A_{xx}$ have small multipliers there. This proves \eqref{eq:err}.

Without differentiation the same splitting gives $|\Delta Q|\le CM$.
For $|\Delta A|\,|d_h P|^2$ use
$|d_h P|\le C|h|W^{-2}$ up to $|h|=W/2$, enlarging $C$ for $|x|\le2$,
and the uniform bound beyond. For the other terms use
$\int\min(|h|,1)\min(|h|,\sqrt{|h|})\dd h/h^2<\infty$.
The left side of \eqref{eq:char} is the absolute value of
\[
 \Delta V\,P'-\pi K(p)Hr-\pi\Delta K\,H P'+\Delta Q .
\]
The factors $P'$ and $H P'$ absorb $\sqrt W\log(2W)$ and $\sqrt W$
respectively, proving \eqref{eq:char}.

\paragraph{Energy.}
Pair \eqref{eq:rj} with $r_j$. Dilation contributes
$-c(j+1/2)\norm{r_j}_2^2$ and transport contributes
$-\int V'(p)|r_j|^2/2$. These integrations by parts use cutoffs
at radius $R$, linear growth and $L^2$ tails. For diffusion use
\begin{equation}\label{eq:diff}
 2\int k w\Lambda w=\int w^2\Lambda k+
 \frac1\pi\iint k(x)\frac{(w(x)-w(y))^2}{(x-y)^2}\dd x\dd y,
 \qquad k=K(p).
\end{equation}
Indeed $2w\Lambda w-\Lambda(w^2)$ is the integral of the squared
difference against $1/(\pi h^2)$. Move $\Lambda$ to $k$ with truncated
kernels and pass to the limit using \eqref{eq:half} and the uniform
symmetric second-difference bound $C\min(|h|^{3/2},1)$ on $k$.
The double integral with its factor is at least
$2K(B)\norm{\Lambda^{1/2}w}_2^2$. Also $\Lambda k$ is bounded and
vanishes in the outer limit of \eqref{eq:outer}, by symmetrization,
the $C^{1,1/2}$ bound and decay of $p'$ up to $O(M)$.
The potential and transport therefore cost an arbitrarily small multiple
of $M^2$ plus a local $H^1$ cost. Local interpolation and
\eqref{eq:err} give \eqref{eq:energy}, for example with $2a=c/2$.
Integrate first on compact positive time intervals of the smooth
physical solutions, where all the Sobolev norms needed are finite,
and use continuity at the initial time.
\end{proof}

\subsection{The linear limit on finite intervals}\label{sec:limit}
Fix $0<S<\infty$. For $M(0)$ small and
$\norm{v(0)}_\infty\le B-\norm P_\infty-1$, \eqref{eq:energy}
with an integrating factor $\exp(-Cs)$ gives
\begin{equation}\label{eq:finite}
 \sup_{[0,S]}M+\left(\int_0^S D^2\dd s\right)^{1/2}\le C_S M(0),
 \qquad
 \sup_{[0,S]}\norm v_\infty\le\norm{v(0)}_\infty+C_S M(0).
\end{equation}
For the second estimate integrate \eqref{eq:char} along characteristics.
The velocity grows at most linearly, is continuous by local truncation
of the paired integrals, and is uniformly Lipschitz in space by
\eqref{eq:outer}. In either time direction the integral equation on
continuous paths is a contraction on intervals shorter than half the
reciprocal Lipschitz bound. Thus continuity preserves both small $M$
and the slope bound, with room to spare if $M(0)$ is small enough.
The physical curvature is controlled in $L^\infty$ and its $L^2$ norm
is at most $\ell^{-1/2}(\norm{P'}_2+M)$. Section~\ref{sec:classical}
gives continuation through $S$. This also applies to restarts.

We need only a weak first variation in $X$. We give the compactness
and time integration details since the slope perturbation need not be
small at infinity.

\paragraph{Integration and weak convergence.}
We use norm integrals, with the norm bounded by the
integral of the norm by simple approximation, or by Riemann sums on
compact intervals of continuity and norm-integrable tails. The Hilbert
spaces here are separable. For $L^2(\R)$ use the circle basis on
countably many disjoint intervals after rescaling, then use Fourier
weights, parity projections and products of bases for time-dependent
spaces. Measurable coordinates suffice for strong measurability by finite
expansions and pointwise norm convergence. One may approximate by the
first point of a countable dense set within $1/n$ and truncate its
range by dominated convergence. Bounded sequences have weakly convergent
subsequences by diagonal coordinate convergence, the bounds on finite
sums of squares and finite approximation of test vectors. These sums
also give weak lower semicontinuity of the norm. Bounded finite-rank
operators take weak convergence to norm convergence.

\paragraph{Time regularity and local compactness.}
A distributional time derivative in $L^2$ in time with values in a Hilbert
space determines the locally integrable function up to a constant by
integration. Test in each coordinate and subtract the integral using
Fubini. Every smooth compact test of integral zero is a test derivative,
and equality on such tests gives the assertion by density for the
locally square-integrable functions here. Weak continuity or initial
terms determine endpoints. For a sequence bounded in $L^\infty H^1$
with time derivatives bounded locally in $L^2 L^2$, a fixed smooth
spatial cutoff gives time modulus $C|s-u|^{1/2}$ in $L^2$ by
Cauchy--Schwarz. At each time spatial compactness follows from the $H^1$
bounds and Arzelà--Ascoli \cite[Theorem 6.1.6]{Lebl}. Extract at dense
times, then use the modulus for uniform convergence in $L^2$ and
interpolate. Increasing the cutoffs diagonally gives compactness in
$C([0,S],H^\nu_{\rm loc})$ for $0\le\nu<1$.

We will also use that a weakly $L^2$-continuous $w\in L^2 H^{1/2}$
with $w_s\in L^2 H^{-1/2}$ satisfies
\begin{equation}\label{eq:time}
 \norm{w(t)}_2^2-\norm{w(u)}_2^2
 =2\Rea\int_u^t \la w_s,w\ra\dd s
\end{equation}
with the indicated duality. Truncate frequencies to $|\xi|\le n$.
The derivative now takes $L^2$ values and the identity follows from
the integral representation by expanding the square and splitting the
time square into triangles. Pass to the limit by Cauchy--Schwarz in the
two indicated spaces and dominated convergence at the endpoints.
Continuity of norms and weak continuity give strong continuity.

\begin{lem}\label{lem:weak}
Under the slope margin of \eqref{eq:finite}, suppose $\eps_i\downarrow0$,
$M_i(0)=O(\eps_i)$ and $r_i(0)/\eps_i\rightharpoonup z$ in $X$.
Then $r_i(s)/\eps_i\rightharpoonup S_s z$ in $X$ at each time, with
convergence in $C([0,S],H^\nu_{\rm loc})$ for $0\le\nu<1$.
Here $S_s$ is a strongly continuous bounded linear evolution on each
finite interval, satisfying \eqref{eq:energy} and generated in the
weak sense by
\begin{equation}\label{eq:linear}
 R_s=-c(xR)'+\partial_x DG(P)\left[\int_0^x R(s,y)\dd y\right].
\end{equation}
\end{lem}

\begin{proof}
By \eqref{eq:finite}, $R_i=r_i/\eps_i$ is bounded in $L^\infty X$
and $L^2 H^{3/2}$. Its time derivative is locally bounded in $L^2 L^2$
by \eqref{eq:rj} and \eqref{eq:err} with $j=0$. Extract by the preceding
compactness argument. Local restrictions determine any pointwise weak
subsequential limit in $X$, giving weak convergence along this subsequence
at every time and, by the same argument at converging times, weak
continuity of the limit. A further weak subsequence in $L^2 H^{3/2}$
has the same limit by local testing.

To obtain \eqref{eq:linear} it suffices to pass in the slope equation
after one spatial integration by parts. Taking $\nu>1/2$ gives local
$C^1$ convergence of $v_i/\eps_i$ in space, uniformly in time.
For $\Delta V/\eps_i$ the two tails are uniformly small on bounded
$x$ by the paired estimates, and the middle part differentiates by the
mean-value formula. For $\Delta Q/\eps_i$ its integrand is uniformly
$O(1)$ at zero and $O(|h|^{-3/2})$ at infinity on bounded $x$.
Products with $P'$ converge there by \eqref{eq:drift}, and
$V(p_i)\to V(P)$ there. The factors $H R_i$ pass weakly by the $L^2$
isometry and local uniform convergence of their coefficients. The
difference multiplying $H P'$ uses the ordinary derivative of $K$.
Thus $DG(P)[v]$ denotes the sum of the first variations of the three
terms in \eqref{eq:split}, varying $q$ by $q_h[v]$. The paired bounds
apply to the linear variations even for growth $O(\sqrt{|x|})$ of the
primitive. This proves the equation with the stated initial value.
For existence from arbitrary $z\in X$ approximate it strongly by even
smooth compact $z_i$. Take initial slopes
\[
 \psi(x/L_i)P(x)+\eps_i\int_0^x z_i(y)\dd y
\]
with a smooth even cutoff $\psi$ as in Section~\ref{sec:tools}, and
add an odd correction vanishing near zero to cancel the constant tails.
Choose $\eps_i=o(1/(i(1+\norm{z_i}_1)))$. On the right use minus the
constant tail times a smooth transition from zero to one outside the
support, reflected oddly on the left. For transition length $l\ge1$
its derivative has $X$ norm at most $C\eps_i\norm{z_i}_1/\sqrt l$,
which can be made $o(\eps_i)$. Take $L_i$ large enough that
$\norm{(\psi(\cdot/L_i)P-P)'}_X=o(\eps_i)$ by decay and scaling.
The scaled primitive and correction are uniformly $o(1)$.
Integration of each compact odd slope from $-\infty$ gives a smooth
compact even height. The preceding limit therefore gives existence
for every $z$.

For uniqueness we justify the linear form of \eqref{eq:energy} on
$L^\infty X\cap L^2 H^{3/2}$ with weak continuity in $X$.
First take smooth compact even $r$ with odd primitive $v$, and apply
\eqref{eq:err} at $P+\lambda v$, dividing by $|\lambda|$. Its proof
used only the indicated bounds on smooth bounded odd slopes. On truncated
integrals and compact $x$ ranges differentiate at zero. The uniform tail
bounds, or distributional convergence from the slope formula and weak
$L^2$ lower semicontinuity, give \eqref{eq:err} for the first variation
with no size restriction on $r$. Approximate in $H^{3/2}$ to extend the
estimate. The formula tested on compact sets passes by the paired bounds
and local convergence of the primitive.

Remove dilation by $x=\e^{cs}y$. The norm changes on finite intervals
are bounded by Fourier substitution. Dilations and their adjoints are
strongly continuous on fixed vectors by substitution first on smooth
compact spatial or frequency tests and then by density. The change in
the weak equation follows by the chain rule on space-time tests.
Here $V(P)$ is bounded by using decay of $P'$ below $W/2$, boundedness
up to $2W$ and pairing beyond, with $W=1+|x|$. Its first two derivatives
are bounded. Thus the differentiated linear equations for $j=0,1$
in the new coordinates have time derivatives in $L^2 H^{-1/2}$,
by the multiplier bounds of Section~\ref{sec:tools} on the transport
and diffusion coefficients and the linear error estimate.
Apply \eqref{eq:time} to $r_j(s,\e^{cs}y)$, weakly continuous by the
$X$ bound and local convergence. Its squared norm is
$\e^{-cs}\norm{r_j}_2^2$, so $-c(j+1)$ contributes $-c(j+1/2)$
to half the derivative of the unscaled squared norm per unit squared
norm. Transport and diffusion pairings follow by $H^{1/2}$ density,
the multiplier bounds and \eqref{eq:diff}.

This proves \eqref{eq:energy} for the linear equation and strong
continuity in $X$. The integrating factor proves uniqueness and the
finite-interval bounds in $X$ and $L^2 H^{3/2}$. The limits therefore
hold for the full sequence and uniqueness gives linearity and
$S_{s+t}=S_s S_t$. The same compactness argument applies to the
linear evolution of bounded initial sequences.
\end{proof}

\subsection{The finite-dimensional part of the evolution}\label{sec:finite}
Write $S=S_1$. For any weakly null unit-ball sequence $z_i$ in $X$,
local compactness on $[0,1]$ for the linear equation and \eqref{eq:energy}
give $\limsup\norm{S z_i}\le\e^{-a}$. For each $\gamma>\e^{-a}$ the
norm of $S$ on the orthogonal complement of a sufficiently large finite
coordinate space is therefore less than $\gamma$. Otherwise unit vectors
in successive tails would contradict this bound.

Complexify $X$ for the moment, which preserves the norm of a real
operator. With $\e^{-a}<\gamma<1$ write $S=D_0+A_0B_0$ with
$\norm{D_0}<\gamma$ and $B_0:X\to\C^k$, $A_0:\C^k\to X$ bounded.
For $|\lambda|>\gamma$ put $R_0=(\lambda I-D_0)^{-1}$ by geometric
series. Multiplication gives
\[
 R(\lambda)=(\lambda I-S)^{-1}
 =R_0+R_0 A_0(I-B_0 R_0 A_0)^{-1}B_0 R_0
\]
away from isolated zeros of the determinant, which tends to one at
infinity. The Laurent principal parts have finite rank by the adjugate
formula and Taylor expansion of the other factors. There are finitely
many zeros outside each fixed larger radius. Choose
$\gamma<\delta<\rho<1$ with no such zeros on $\delta\le|\lambda|\le\rho$.
Put
\[
 Q_0=\frac1{2\pi\ii}\oint_{|\lambda|=\rho}R(\lambda)\dd\lambda,
 \qquad \Pi=I-Q_0 .
\]
The integral is unchanged at radius $\delta$. Here and below the scalar
contour formulas \cite[Theorems 3.3.1 and 5.3.2]{Lebl} apply by bounded
linear functionals and Hahn--Banach, with winding numbers on nested
circles given by geometric series. Integrating
$R(\lambda)R(\mu)=(R(\mu)-R(\lambda))/(\lambda-\mu)$ on the outer
$\lambda$ and inner $\mu$ circles gives $Q_0^2=Q_0$. On a circle beyond
$\norm S$ the integral gives the identity, so the difference $\Pi$ has
finite rank by residues. Both projections commute with $S_s$ and preserve
the real space by conjugation. Return to that space and put
$Y=\ker\Pi$, $U=\operatorname{ran}\Pi$.

For integers $n\ge0$, $SR=\lambda R-I$ gives
\[
 S^n Q_0=\frac1{2\pi\ii}\oint_{|\lambda|=\delta}\lambda^n R(\lambda)
 \dd\lambda .
\]
Thus $\norm{S_t|_Y}\le C\delta^t$ for $t\ge0$ by the finite-interval
bounds. Choose $\tau>\rho$ sufficiently close that the intervening
closed annulus contains no determinant zero. Integrating
$\lambda^{-n}R(\lambda)$ on the very large circle minus the circle
of radius $\tau$, with factor $1/(2\pi\ii)$, gives operators $R^{\mathrm{out}}_n$
with $R^{\mathrm{out}}_0=\Pi$ and $S R^{\mathrm{out}}_n=R^{\mathrm{out}}_{n-1}$ for $n\ge1$, since the
integrals of $\lambda^{-n}$ cancel. Thus $S$ is onto $U$ from $U$
using $\Pi R^{\mathrm{out}}_1$ and hence invertible there by finite dimension.
For $U\ne0$, $\Pi R^{\mathrm{out}}_n$ and the contour lengths give
$\norm{(S|_U)^{-n}}\le C\tau^{-n}$. Fix $\rho<\sigma<\min(1,\tau)$.

\subsection{Selecting one fixed initial height}\label{sec:select}
There is a large integer $N$, followed by a choice of arbitrarily small
fixed $\kappa>0$ and then $R_*>0$, with the following property.
Write $\beta=\sigma^N$. If $0<R\le R_*$ and
\begin{equation}\label{eq:initial}
 \norm{Q_0 r(0)}\le R,\quad \norm{\Pi r(0)}\le\kappa R,\quad
 \norm{v(0)}_\infty\le B-\norm P_\infty-1 ,
\end{equation}
then the solution continues through $N$ with $\sup M\le C_N R$,
increase in $\norm v_\infty$ at most $C_N R$, and
\begin{equation}\label{eq:step}
 \norm{Q_0 r(N)}<\beta R,\qquad
 \norm{\Pi r(N)-S_N\Pi r(0)}<\beta\kappa R/2 .
\end{equation}
Also $\norm{S_N u}\ge2\beta\norm u$ for $u\in U$. Omit estimates on
$U$ when $U=0$.

Indeed \eqref{eq:finite} gives the interval bounds. For fixed $N$
the second error in \eqref{eq:step} divided by $R$ tends uniformly
to zero as $R\downarrow0$ by weak subsequential convergence in
Lemma~\ref{lem:weak} and finite rank. For the first take
$\kappa_i,R_i\to0$ and extract $r_i(0)/R_i\rightharpoonup z$ in $X$
with $z\in Y$, $\norm z\le1$. Then $\Pi r_i(N)/R_i\to0$, and
\begin{align*}
 \limsup_i\norm{r_i(N)/R_i}^2
 &\le\e^{-2aN}+C\int_0^N\e^{-2a(N-t)}\norm{\chi S_tz}_2^2\dd t\\
 &\le C_0\delta^{2N}
\end{align*}
by \eqref{eq:energy}, local convergence and $\e^{-a}<\delta$, with
$C_0$ independent of $N$. Choose $N$ so $\sqrt{C_0}\delta^N<\beta/2$
and the lower bound on $S_N|_U$ holds by the inverse estimate.
The sequential argument gives the first inequality for all sufficiently
small $\kappa,R$. Fix $\kappa$ and decrease $R_*$ for the other bounds.

Choose a linear map $E$ from $U$ to even compact smooth functions of
integral zero with $\Pi E=I_U$. Such functions are dense in $X$ by
smooth approximation followed by a diffuse smooth bump correcting the
integral, so they project onto $U$. Put
$d_L=(\psi(\cdot/L)P-P)'$, $0\le\psi\le1$ as before. Then $d_L\to0$
in $X$. Take $\norm{Q_0}\norm E\kappa<1/4$, then $R$ small and $L$
large. Prescribe
\begin{equation}\label{eq:shoot}
 r(0)=(I-E\Pi)d_L+Eu,\qquad \norm u\le\kappa R .
\end{equation}
The slope is the cutoff profile plus the primitives from zero of even
compact corrections of zero integral, hence is odd and compact. Integrate
from $-\infty$ to obtain smooth compact even heights. The $Q_0$ component
has norm $<R/2$ and $\norm{v(0)}_\infty\le\norm P_\infty+1$ since
the primitives on the fixed finite-dimensional correction space are
bounded. With $C_N R/(1-\beta)<1$, the slope margin in \eqref{eq:initial}
therefore persists at each admissible step.

For $U\ne0$ identify it with Euclidean space by orthonormal coordinates.
Set $R_j=\beta^j R$, $F_j(u)=\Pi r(jN)$ and
$D_0=\{\norm u<\kappa R\}$, so $F_0(u)=u$. Inductively
\eqref{eq:step} defines $F_{j+1}$ on the compact closure of $D_j$ and we set
\[
 D_{j+1}=\{u\in D_j:\ \norm{F_{j+1}(u)}<\kappa R_{j+1}\}.
\]
Continuity follows from the continuous physical semiflow in $H^{7/4}$
and boundedness of the final curvature differences in $X$, which gives
weak $X$ continuity by identification in distributions, hence continuity
after $\Pi$. On $\partial D_j$ the current constraint is an equality.
Indeed this holds initially, and the straight homotopy between $F_{j+1}$
and $S_N F_j$ there has norm greater than $\kappa R_{j+1}$ by
\eqref{eq:step} and the lower bound on $S_N|_U$. Thus
$\overline D_{j+1}\subset D_j$, so earlier constraints are strict
at the next boundary.

Let $A=S_N|_U$. The degree of $A^{-j}F_j$ in $D_j$ at zero is one for
$j=0$ by normalization and excision \cite[Definition 4.1 and Theorem 4.2]{Degree}.
Apply $A^{-j-1}$ to the straight homotopy. Its zeros stay in a compact
subset of $D_j\times[0,1]$ since there are none on the boundary.
Homotopy invariance gives degree one for $A^{-j-1}F_{j+1}$ in $D_j$,
hence by excision in $D_{j+1}$. Here additivity gives zero degree for
an empty preimage by taking both subsets empty, and excision by taking
one empty. In particular $D_{j+1}$ is nonempty. The nested compact closures
have a common point by subsequence extraction, and it meets every
constraint strictly. When $U=0$ simply iterate the estimates.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:profile}]
For the single height just obtained we have a classical solution on
$0\le t<1/c$ with uniformly bounded physical slope. On step $j$ the
bound $C_N R_j$ for $M$ tends to zero. At each fixed $x$,
$v(s,x)\to0$ by integration from zero. Since $P$ is odd and nonzero,
choose $X_1,X_2$ with $P(X_1)\ne P(X_2)$. Then
$f_x(t,\ell X_j)\to P(X_j)$ for $j=1,2$. This excludes even a jointly
continuous slope extension at $(1/c,0)$, proving maximality by
Section~\ref{sec:classical}. Choose $P'(X_0)\ne0$ by the mean-value
theorem. The $H^1$ embedding gives
$\ell f_{xx}(t,\ell X_0)=P'(X_0)+o(1)$.
\end{proof}
\section{A strip equation for the profile}\label{sec:strip}

We look for a profile by prescribing its weighted curvature. The spatial
change $X=L\sinh\tau$ puts the two infinities at exponential scales,
while a bounded perturbation of the weighted curvature allows the
limiting slopes to change. First we give the equation and estimates for
this choice of variable. Section~\ref{sec:residual} bounds the residual
and Section~\ref{sec:inverse} proves invertibility and constructs the
profile. Appendix~\ref{sec:arith} specifies the finite computations
used in the bounds. All input decimals are exact.

\subsection{Coordinates and secants}\label{sec:coords}
From here on $X$ denotes the spatial map, and $s=\Rea\tau$ is a spatial
parameter. Take $c,L$ from \texttt{cl.dat} and $m,a_1,\ldots,a_{960}$
from \texttt{map960\_4.dat}, in that order. Thus
$.025<c<.026$, $3.19<L<3.2$ and $1.748<m<1.750$. Define
\begin{align*}
 X(\tau)&=L\sinh\tau,\quad W(\tau)=L\cosh\tau,\quad \Omega_s=L\cosh s,
 \qquad z(\tau)=\arctan\sinh(\tau/8),\\
 D&=\frac{2m}{c(1+m^2)},\qquad
 \cH(\tau)=\sum_{j=1}^{960}a_j(\cos(2jz(\tau))-1),\\
 F(\tau)&=m(W(\tau)-L)+D\log\cosh\tau+\cH(\tau).
\end{align*}
Use $z'=\sech(\tau/8)/8$ and $(\log\cosh\tau)'=\tanh\tau$ with
zero initial values for the primitives on $|\Ima\tau|\le.45$.
In particular $\e^{\pm\ii z}=\sech(\tau/8)\pm\ii\tanh(\tau/8)$.
In these coordinates write $P_0$ for the approximate slope at $X(\tau)$
and $w_0$ for the physical second derivative times $W^2$. Thus
\begin{align}
 P_0&=F'/W=m\tanh\tau+(D\tanh\tau+\cH')/W,\notag\\
 w_0&=W P_0'=mL\sech\tau+D(1-2\tanh^2\tau)+\cH''-\tanh\tau\,\cH'.
 \label{eq:w0}
\end{align}
The right limit of $P_0$ is $m$.

Put $\delta=.18$. Let $\cX$ be the even bounded holomorphic functions
on $|\Ima\tau|<\delta$ continuous on the closed strip, with supremum
norm, and $\cY$ the odd analogue. We impose reality on the axis
(equivalently conjugation symmetry) except when taking complex
perturbations. These spaces are complete by uniform convergence and
the holomorphic limit theorem. For $w\in\cX$ define
\begin{equation}\label{eq:primitive}
 U'=w/W,\qquad f'=W U,\qquad U(0)=f(0)=0,\qquad \mu=U(+\infty).
\end{equation}
These primitives exist on the strip, $U$ is odd, $f$ even, and $1/W$
decays exponentially, giving the limit. In formulas for the perturbed
equation use the simultaneous substitutions
\begin{equation}\label{eq:replace}
 (m,F,P_0,w_0)\ \longmapsto\ (m+\mu,F+f,P_0+U,w_0+w)
\end{equation}
without recalculating $D$. They preserve the primitive relations.

We use the elementary complex analysis of
\cite[Theorems 2.2.8, 3.2.13, 3.3.1, 3.3.4, 3.3.8, 3.4.5, 5.3.2,
5.4.2 and Corollaries 3.2.12, 3.3.7, 5.4.3]{Lebl}.
A bounded holomorphic function continuous on a closed horizontal strip
is bounded by its edge supremum. Multiply by $\exp(-\eps\tau^2)$,
apply the maximum principle on long rectangles and let $\eps\downarrow0$.
Dividing first by an exponential with log modulus interpolating the
logs of the two positive edge bounds gives the three-lines estimate,
with zero bounds by approximation. Applying norm-one functionals gives
these estimates and Cauchy bounds in norm by Hahn--Banach. For arrays
or integrable kernels we use local Cauchy expansions with integrable
coefficient bounds. Linear interpolation on a real interval of length
$d$ costs at most $d^2/8$ times the supremum norm of the second
derivative by Taylor expansion about the evaluation point and the two
endpoint weights.

The image of $|\Ima\tau|\le b$ under $W$, for $0<b\le.45$, is
\[
 \Rea W\ge L\cos b\sqrt{1+(\Ima W/(L\sin b))^2}.
\]
For nonzero fixed imaginary part the right side with $y$ in place
of $b$ decreases from infinity as $0<y\le b$ increases, with
$L\sinh s\sin y=\Ima W$. For zero use both axes. The region is convex
by the second derivative of the right side. The only identifications
are $\pm\tau$ by the quadratic in $\e^\tau$. Thus an even analytic
height here is holomorphic as a function of $W$ in the interior, also
at $L$ by its even series and the nonzero derivative of $W$ with
respect to $\tau^2$. Its derivative in $W$ is $Q=P_0/\tanh\tau$
with the removable value at zero. In this section $Q$ denotes this
derivative.

For $\tau=s+\ii r$, $v=u+\ii r'$ put
\begin{equation}\label{eq:secant}
 h=X(\tau)+X(v),\qquad
 q=\frac{F(\tau)-F(v)}h
 =\tanh\left(\frac{\tau-v}2\right)\frac{F(\tau)-F(v)}{W(\tau)-W(v)} .
\end{equation}
The last quotient averages $Q$ over a straight segment in the $W$ plane.
Use continuous limits at coincidences and from the interior on the edges.
Likewise $q_U=(f(\tau)-f(v))/h$ uses $U/\tanh\tau$. The hyperbolic
addition formula bounds the modulus of the $\tanh$ factor by one and
its imaginary part in magnitude by $\tan(|r-r'|/2)$.

\subsection{The operator and the contour correction}\label{sec:operator}
Take $v=u+\ii r$ and integrate in real $u$. Using \eqref{eq:V} put
\begin{align}
 V&=\int K(q)\frac{W(v)}h\dd u-2\ii r K(m),\notag\\
 \cN(w_0)(\tau)&=(cX(\tau)-V)\frac{w_0(\tau)}{W(\tau)}
    -W(\tau)\int J(P_0(\tau),q)\frac{W(v)}{h^2}\dd u .
 \label{eq:N}
\end{align}
Use \eqref{eq:replace} throughout for $\cN(w_0+w)$. Pair at infinity
and combine the integrands at a local pole. On the real line the
substitution $y=-X(v)$ reverses orientation. Evenness of the height
and Section~\ref{sec:slope} give
$\cN=W(cX\partial_X P_0-G(P_0))$, with the slope interpreted in the
physical coordinate. This explains the plus sign in $h$.

To see the correction, use $v=\tau+u$ with symmetric real offset cuts.
The drift integrand has opposite limits $\pm K(m)$. Shifting the real
endpoints by $s$ adds $2sK(m)$, so subtracting $2\tau K(m)$ in these
coordinates gives the displayed formula and an analytic continuation
agreeing on the axis. The $J$ integrand tends to zero at either end.
We justify the convergence and analyticity below.

\subsection{Bounds for the data and chords}\label{sec:moments}
Use Euclidean absolute value on $\C$. On $|\Ima\tau|\le.45$ we have
$.9\Omega_s\le |W|\le\Omega_s$, $|X|\le\Omega_s$, $|\tanh\tau|\le1$.
The following are upper bounds for
$M_k(b)=\sum_j|a_j|\exp(.251bj)(j/4)^k$, and for $Q$ on the
corresponding closed strips.
\begin{equation}\label{eq:table}
\begin{array}{c|rrrr|rr}
 b&M_0&M_1&M_2&M_3&|Q|&|\arg Q|\\\hline
 .18&44&64&184&865&8.1&.25\\
 .21&46&70&213&1080&8.25&.30\\
 .31&54&98&386&2710&9.2&.43\\
 .45&73&210&1718&30125&13&.70
\end{array}
\end{equation}
The first four columns of bounds use the sums in \texttt{moments.jl}.
Since $2|\Ima z|\le.251 b$, we have $|\cH|\le2M_0$ and, by
differentiation, bounds $1.002M_1$, $1.005M_2+.126M_1$ and
$1.01M_3+.4M_2+.06M_1$ for the first three derivatives.
At $.45$ these are at most $212,1760,32000$ respectively.
Equation~\eqref{eq:w0} gives $|w_0|\le350,650,2200$ on the strips
of widths $.18,.31,.45$ respectively. At $.18$ use
\[
 |2\sech^2\tau-1|^2
 =1+4(1-\Rea(\cosh^2\tau))/|\cosh\tau|^4
 \le1+4\sin^2(.18)/\cos^4(.18)<1.1^2.
\]
For the other widths one can use $|1-2\tanh^2\tau|\le3$.

To verify the last two columns, $Q=m+D/W+\cH'/X$ with removable
value at zero. On each indicated upper edge $|X|\ge.56$ and
$|W/X|\le5.6$. Differentiation gives $|Q''|\le2\cdot10^5$, using
$|(1/X)''|\le(1+2\cdot5.6^2)/.56$ and the bounds above. With
spacing $.001$ the interpolation error is at most $.025$.
For $s\ge12$, $|Q-m|\le250/|X|\le.0011$. The sampled bounds up
to $12$ from Appendix~\ref{sec:arith} for $|Q|$ are
$7.97,8.14,9.02,12.59$, with real parts exceeding $1.74$ and
$|\Ima Q|/\Rea Q$ at most $.183,.216,.345,.63$, respectively.
Interpolation, reflection and the maximum principle on supporting
half-planes give \eqref{eq:table}. The convex averages satisfy the
same bounds. For equal imaginary parameters this gives $|K(q)|\le1$
and $|q\pm\ii|\ge\cos\theta$, where $\theta$ bounds $|\arg Q|$.
In general the latter bound loses at most the bound for $|Q|$ times
$\tan(|r-r'|/2)$, by first dropping the imaginary part of the $\tanh$
factor. At distance at least $\kappa$ from both poles, partial fractions
give $|K^{(j)}|\le j!\kappa^{-j-1}$.

For $\norm w\le1$ on the $.18$ strip,
\begin{equation}\label{eq:U}
 |U|\le\frac{\pi/2+.18}{L\cos(.18)}<.56,\quad
 |U/\tanh\tau|\le1,\quad |q_U|\le1,\quad |f|\le\Omega_s.
\end{equation}
For the ratio use $|\tanh\tau|\ge\tanh|s|$ when $|s|\ge.7$.
Inside use $|\sinh\tau|\ge.99|\tau|$ since
$|\sin r|\ge.994|r|$, $|\cosh\tau|\le\cosh(.7)$ and
$|U(\tau)|\le|\tau|/(L\cos(.18))$ on the radial segment.
Convexity gives the secant bound also for unequal shifts.
Integrate first on the imaginary axis and then horizontally for $f$.
With $\sigma_s=\sgn s$, on the two halves
\begin{equation}\label{eq:Utail}
 |U-\sigma_s\mu|\le2/\Omega_s,\qquad
 |f-\mu W|\le5(1+|s|).
\end{equation}
Indeed $\cosh s\int_s^\infty\sech v\dd v\le\pi/2$ for $s\ge0$
by shifting the integration variable.
\subsection{Analyticity and bounds for the operator}\label{sec:analytic}
On $|\Ima\tau|\le.18$ allow complex $\norm w\le.25$ and use the
perturbed notation \eqref{eq:replace}. For equal imaginary parts $q$
stays at distance at least $.71$ from $\pm\ii$, and $|P_0|,|q|\le8.4$.
On wider strips only use the original data. In all these cases
\begin{equation}\label{eq:tails0}
 |F-mW|\le250(1+|s|),\qquad |P_0-\sigma_s m|\le300/\Omega_s
\end{equation}
by the formulas for $\log\cosh,\cH',F$ and the perturbation bounds.

For unperturbed pairs on the $.31$ strip with positive imaginary parts
differing by at most $.125$ and summing to at least $.235$, one has
$|q|\le9.2$ and pole separation $>.32$. With one imaginary part $.06$
and the other within $.10$ of it the unperturbed separation is at least
$.55$. In fact \eqref{eq:secant} gives
\[
 \frac{|h|}{\Omega_s+\Omega_u}
 \ge|\sin((r+r')/2)|\cos((r-r')/2)
\]
by factoring $h=2L\sinh((\tau+v)/2)\cosh((\tau-v)/2)$.
Thus we can use lower bounds $\sin r$ for equal positive heights,
$.116$ for the $.31$ pair above, and $.0099$ for the inner pair.
We will use
\begin{equation}\label{eq:measures}
 \int_{|u|\le |s|+12}\frac{\Omega_u\dd u}{\Omega_s+\Omega_u}\le26,\quad
 \int\frac{\Omega_u\dd u}{(\Omega_s+\Omega_u)^2}\le\frac\pi L,\quad
 \int\frac{\Omega_s\Omega_u\dd u}{(\Omega_s+\Omega_u)^2}\le8 .
\end{equation}
Integrate $\Omega_u/\Omega_s$ to $|s|$ on each half for the first,
$1/\Omega_u$ for the second, and use
$\cosh a/\cosh b\le2\e^{a-b}$ for $0\le a\le b$ on each half
for the last.

For $l=|u|-|s|\ge12$, we have $\Omega_s/\Omega_u\le2\e^{-l}$
and $|W(v)-\sigma_u X(v)|=L\e^{-|u|}$. Consequently
\begin{align}
 |W(v)/h-\sigma_u|&\le4\e^{-l},&
 |q+\sigma_u m|&\le2000(1+l)\e^{-l},\notag\\
 |q_U+\sigma_u\mu|&\le40(1+l)\e^{-l}
 \qquad\text{for a unit variation}.\label{eq:tails}
\end{align}
In the last bound $U,\mu$ come from \eqref{eq:primitive} in an
additional direction of norm at most one, independent of the base
perturbation of norm at most $.25$. Use $F(\tau)-F(v)+\sigma_u m h$, \eqref{eq:tails0}, $|m|\le2$
and $(2+|s|+|u|)/\Omega_u\le2(1+l)\e^{-l}$. Differentiating on this
short terminal segment in $q$ bounds the drift integrand minus
$\sigma_u K(m)$ by $10^4(1+l)\e^{-l}$, and its unit first variation
minus $\sigma_u K'(m)\mu$ by $10^5(1+l)\e^{-l}$. This gives uniform
paired convergence. From \eqref{eq:measures} with $|K|\le1.41,1,3.125$
respectively, the correction and the tails, we obtain
\[
 |V|\le220\ \text{on the $.18$ edge},\quad
 |V|\le90\ \text{on the $.45$ edge},\quad
 |V|\le800\ \text{for the unequal $.31$ pair}.
\]
In the last case keep the correction at the height of the second
variable, with that line fixed as the first variable moves in a collar.

We explain boundedness through the real axis where separate estimates
on the two poles would fail. At $v=-\tau$ the expansion
$q=P_0-h w_0/(2W^2)+O(h^2)$ cancels the poles in \eqref{eq:N}.
For $|u+s|<1/10$, $|r|<1/40$, the disk of radius $\Omega_s/10$ about
$X(\tau)$ lifts holomorphically to the $.18$ strip. Indeed on
$|z|=.14$, $|W(\tau)|\ge.999\Omega_s$ and
\[
 |X(\tau+z)-X(\tau)-W(\tau)z|
 \le\Omega_s(\exp(.14)-1-.14)\le.012\Omega_s .
\]
For any target in the disk the linear part minus that target dominates
the remainder. Rouché's theorem gives a unique simple root and the
local inverse theorem gives the lift, with $|W|$ comparable to $\Omega_s$.
The first three physical derivatives of the height there are bounded by
$C,C\Omega_s^{-2},C\Omega_s^{-3}$, respectively, by \eqref{eq:w0},
the primitive relations and interior Cauchy estimates. For
$|h|\le.07\Omega_s$ Taylor's formula therefore has error
$O(|h|^2\Omega_s^{-3})$ in the secant expansion above. After cancellation,
multiplication by $W(\tau)W(v)/h^2$ leaves a uniform bound. For larger
$|h|$ in this range use the direct denominator bound. Outside the
neighborhood $|h|$ is at least a fixed multiple of $\Omega_s+\Omega_u$
on matching lines, and the tail estimates apply.

With $v=\tau+u$ these bounds also give holomorphy across the real axis.
Remove the divided differences locally and truncate at a fixed radius
on each compact set, taking the paired tails uniformly. Away from the
axis the integrals converge absolutely after subtraction of the odd
limits. On a ball strictly inside $\norm w\le.25$, the power series in
increments converge in strip norm by Cauchy coefficient bounds on a
larger ball and geometric summation. The coefficients are homogeneous
polynomials by expansion of the rational kernels on compact subsets,
pole separation and the local cancellation. Polarization yields the
Fréchet derivatives. The output is odd also for complex inputs and
real on the axis for real inputs.

For the edges we have the sharper estimate
\begin{equation}\label{eq:sharp}
 \int \Abs{\frac{W(\tau)W(v)}{h^2}}\dd u\le\frac\pi{\cos r\sin r}
 \qquad(r=r'>0)
\end{equation}
by retaining the square of $\Rea h$ and the contribution $\Omega_s\sin r$
to $\Ima h$, and substituting $L\sinh u$. Thus on the $.18$ strip
$\norm{\cN(w_0+w)}\le60000$ for $\norm w\le.25$ by
$|J|\le 2\cdot17\cdot1.41+17^2/.71^2$, weighted curvature at most
$351$ and $|W|\ge3.13$. On the unperturbed $.45$ strip the bound is
$10^6$ by $|J|\le2\cdot26+26^2/.76^2$ and $|w_0|\le2200$.
Here we used the strip maximum principle. On the $.01$ ball it follows
that
\begin{equation}\label{eq:second}
 \norm{\cN''(w_0+w)}\le4\cdot60000/.24^2<4.2\cdot10^6 .
\end{equation}
The diagonal Cauchy bound costs $2!$ and polarization with the sum and
difference at most another factor two.

\subsection{The limit at the ends}\label{sec:large}
On the upper edge $r=.18$ for $s\ge31$ we claim, in the perturbed
notation of \eqref{eq:replace} throughout the $.25$ ball,
\begin{equation}\label{eq:infty}
 |\cN(w_0)(\tau)-c w_0(\tau)-2mK(m)|\le10^9(1+s)\e^{-s}.
\end{equation}
The local term has this error with constant $10^6$ by the drift bound.
Write $E_a=L\e^{a+\ii r}/2$ for $a\ge0$. For $u\ge0$ replace $W,X$
at $\tau,v$ by $E_s,E_u$ with errors at most $2\e^{-s},2\e^{-u}$
respectively and replace the heights by $mE_s,mE_u$. For $u<0$
use $\overline E_{|u|},-\overline E_{|u|}$ for $W(v),X(v)$ and
$m\overline E_{|u|}$ for the height. The limiting $q$ is then $m$
on the negative half and $m\tanh((s-u)/2)$ on the positive half.

Both approximate denominators have modulus at least
$.99\cdot.17(\Omega_s+\Omega_u)$ since $|h|\ge.179(\Omega_s+\Omega_u)$
and the change is at most four. The error in $q$ is at most
$5000(2+s+|u|)/(\Omega_s+\Omega_u)\le10^4(1+s)/\Omega_s$
by the cosh ratio. The slope error is at most $300/\Omega_s$.
The secant segments are within $.001$ of the indicated limits.
Use $|m|\le2$, $|\Ima m|\le.14$ and partial fractions with separation
$.85$ to get $|J|\le70$, $|J_p|\le30$, $|J_q|\le260$ there.
The error with the original measure costs at most
$18(260\cdot10^4(1+s)+9000)/\Omega_s$ by \eqref{eq:sharp}.

The limiting $J$ vanishes for $u<0$. For $u\ge0$ the exponential
replacements give relative measure error at most
$50(\e^{-2s}+\e^{-2u}+1/\Omega_s)$ compared with
$\e^{u-s}/(1+\e^{u-s})^2$. This density integrates to at most one
and is bounded by $\e^{u-s}$ for the term with $\e^{-2u}$, so the
integrated absolute measure error is at most $200\e^{-s}$.
Set $k=\e^{u-s}$ and extend to zero at cost at most $70\e^{-s}$. Then
\[
 \int_0^\infty J\left(m,m\frac{1-k}{1+k}\right)\frac{\dd k}{(1+k)^2}
 =\frac1{2m}\left[(m-q)^2K(q)\right]_{-m}^{m}=-2mK(m).
\]
Indeed $J(m,q)=\partial_q[(m-q)^2 K(q)]$, also along the complex
segment. This integral is subtracted in \eqref{eq:N}, proving
\eqref{eq:infty}.

Return to the original notation and let $\cL=\cN'(w_0)$. Cauchy's
estimate in a unit direction gives for $\norm w\le1$
\begin{equation}\label{eq:linfty}
 |\cL w(\tau)-cw(\tau)-2(K(m)+mK'(m))\mu|
 \le4\cdot10^9(1+s)\e^{-s}<.0045 .
\end{equation}
Also $|(cX-V)/W-c|\le.001$ directly. At negative $s$ use parity
and reflection for real inputs.
\section{From height samples to a slope residual}\label{sec:residual}
The height equation allows accurate evaluation on the real axis.
We need a bound for its derivative on both edges of the strip. We use
a localized interpolation formula before taking the derivative.

For an analytic function with uniform exponential decay at the two
ends of a closed strip of half-width $b$, the infinite trapezoidal
rule of step $\Delta$ and any real offset has error bounded by the
sum of its two boundary $L^1$ norms divided by
$\exp(2\pi b/\Delta)-1$. Indeed sum the translates by $\Delta$ and
multiply by $\Delta$. This continuous periodic function has Fourier
coefficient of index $k$ equal by Fubini to the real-line integral
against $\exp(-2\pi\ii kx/\Delta)$. For $k>0$ shift to the lower
edge by rectangles and for $k<0$ to the upper edge. Summing the
geometric bounds gives a uniformly convergent Fourier series equal
to the periodization by completeness and continuity. Evaluate at the
offset.

For real $\tau=s\ge0$ let $T(F)$ denote the graph velocity with height
$F$ in the coordinate $X$, using only its difference as in
Section~\ref{sec:slope}. Put
\[
 E(s)=T(F)(X(s))-T(F)(0)-c(X(s)P_0(s)-F(s)).
\]
The velocity difference has integrand
\[
 W(v)\left[\frac{(P_0(s)+P_0(v))K(q)}{X(s)+X(v)}
        -\frac{P_0(v)K(q_0)}{X(v)}\right],
 \qquad q_0=-F(v)/X(v).
\]
Use analytic extension at the two removable points. Subtract also
$P_0(s)K(m)\tanh v$, whose symmetric integral and sum on the paired
half-step lattice both vanish.
At $|\Ima v|=.21$ the pole separation is at least
$\cos(.30)-8.25\tan(.105)>.08$. Each quotient of $W(v)$ by a
denominator is bounded by $1/\sin(.21)<5$ from the imaginary part.
Thus the absolute integrand is $<1700$. Beyond $|\Rea v|=s+12$
use \eqref{eq:tails} with first argument $s$ and $0$ and
$|1-\sigma_u\tanh v|\le4\e^{-2|u|}$ for a bound
$3\cdot10^6(1+l)\e^{-l}$, $l=|u|-s$. For $s\le100$ the boundary
norms sum to less than $10^6$. With $\Delta=1/104$ the trapezoidal
error is $<2.6\cdot10^{-54}$.

Use the half-step offset and pair the two signs. For real $v\ge s+134$,
$|P_0|\le8.25$ and the large separation give
\[
 |q-q_0|\le17\Omega_s/\Omega_v,\qquad
 \Abs{\frac{W(v)}{X(s)+X(v)}-\frac{W(v)}{X(v)}}\le2\Omega_s/\Omega_v.
\]
The terms $P_0(s)K(q_0)W(v)/X(v)$ cancel in pairs. Since $|K'|\le1$
on the axis the omitted sum costs $<2000\e^{-134}$. The computed
maximum $<4\cdot10^{-57}$ including roundoff in
Appendix~\ref{sec:arith} gives
\begin{equation}\label{eq:Esamp}
 |E(j\Delta)|\le10^{-53}\quad (|j|\le10400),
\end{equation}
using evenness and $E(0)=0$.

On $|\Ima\tau|\le.45$ define $E$ by the primitive of $-\cN(w_0)$
vanishing at zero. The real-axis identity follows by differentiation
with common far cutoff as in Section~\ref{sec:slope}, integrating the
total $y$ derivative first. Its endpoint constants are independent
of $x$. Thus $|E(\tau)|\le10^6|\tau|$. Put
$\eta(\tau)=\exp(1-\cosh(3\tau))$, bounded by $\exp(-4.5\tau^2)$ on
the real line and by $\e\exp(-.21\cosh(3\Rea\tau))$ on the strip.
For $|s|\le96$ and $|\xi-s|\le.003$, write
\begin{align*}
 E(\xi)\eta(\xi-s)
 &=\sum_{j\in\mathbb Z} E(j\Delta)\eta(j\Delta-s)
       \sinc((\xi-j\Delta)/\Delta)+\mathcal R,\qquad
 \sinc(x)=\frac{\sin(\pi x)}{\pi x},\\
 |\mathcal R|&\le
 \frac{|\sin(\pi\xi/\Delta)|}{2\pi\cdot.447\sinh(.45\pi/\Delta)}
 \sum_{\pm}\int_{\R\pm.45\ii}|E(z)\eta(z-s)|\,|dz| .
\end{align*}
Here $\sinc(0)=1$. Apply residues to the function divided by
$(z-\xi)\sin(\pi z/\Delta)$ on rectangles closed at half-grid
verticals, passing by continuity at grid points. The boundary integrals
sum to less than $4\cdot10^9$ by the envelope above. Both the sine in
the bound and each sinc have modulus at most $2.7$, using the average
of complex exponentials for sinc. Thus $|\mathcal R|<10^{-53}$.
On the real line the sum of translates of $\eta$ is at most
$2+\sqrt{2\pi}/(3\Delta)<90$. Terms with $|j\Delta|>100$ contribute
$<10^{-80}$, using $\cosh(3d)\ge80000+100(d-4)$ and
$|E(j\Delta)|\le10^6(96+d)$ for $d=|j\Delta-s|\ge4$.

Since $|\eta(\xi-s)|>.999$, \eqref{eq:Esamp} and the Cauchy derivative
estimate give $|\cN(w_0)(s)|\le9\cdot10^{-49}$ for $|s|\le96$.
For $|s|\le94$ use three lines on $\cN(w_0)(\tau)\eta(\tau-s)$
between heights zero and $.45$. The lower edge bound is $10^{-48}$
using the double exponential outside $[-96,96]$, and the upper bound
is $3\cdot10^6$. As $\eta(.18\ii)\ge1$ this gives
$|\cN(w_0)(s+.18\ii)|\le7\cdot10^{-27}$.

For $s\ge94$ set $\alpha=\pi/2-z=2\arctan(\e^{-\tau/8})$ on this
edge. Then $|\alpha|\le2.01\e^{-s/8}$, $|\alpha'|\le.126|\alpha|$
and $|\alpha''|\le.016|\alpha|$. Write
$\cos(2jz)=(-1)^j\cos(2j\alpha)$. The magnitudes of the coefficients
of $\alpha^2,\alpha^4,\alpha^6$ in $\cH$ are below
$3\cdot10^{-50},3\cdot10^{-45},3\cdot10^{-40}$ by
\texttt{moments.jl}. The sum of absolute contributions to the
coefficient of $\alpha^8$ is $<4.1\cdot10^9$. Thereafter each majorant
term including the power of $\alpha$ is smaller than $.001$ times its
predecessor by $|2j\alpha|\le.031$ and the factorial ratio.
For one or two derivatives the factors at exponent $n$ are at most
$.126 n$ or $.016n+.126^2 n(n-1)$. Hence
$|\cH'|+|\cH''|\le2\cdot10^{-28}$ and $|w_0+D|\le3\cdot10^{-28}$.
Now $cD=2mK(m)$, so \eqref{eq:infty} gives the required residual
bound here as well. By reflection and the maximum principle,
\begin{equation}\label{eq:res}
 \norm{\cN(w_0)}_{\cY}\le10^{-26}.
\end{equation}
\section{Invertibility and construction of the profile}\label{sec:inverse}
We prove that $\cL=\cN'(w_0):\cX\to\cY$ is invertible on the real
spaces with $\norm{\cL^{-1}}\le10^9$. First suppose
\begin{equation}\label{eq:null}
 \norm w=1,\qquad \norm{\cL w}\le10^{-9}.
\end{equation}
On a line inside the strip, a matrix estimate forces small values of
the primitives of $w$. These bounds persist with controlled loss up
to the edge. There we will show that the multiplication term in $\cL$
dominates the rest, contradicting the unit norm. We then prove
surjectivity separately.

\subsection{The derivative on a horizontal line}
For $\tau=s+\ii r$, $v=u+\ii r$, $r>0$ the derivative is
\begin{align}
 \cL w(\tau)&=A w(\tau)+B U(\tau)
   +\int C(s,u)(f(\tau)-f(v))\dd u+M\mu,\label{eq:der}\\
 A&=(cX-V)/W,\qquad B=-W\int J_p W(v)\dd u/h^2,\notag\\
 C&=-\left(\frac{w_0 K'}{W}+\frac{W J_q}{h}\right)\frac{W(v)}{h^2},
 \qquad M=2\ii r\frac{w_0}W K'(m),\qquad C_0=\int C\dd u.\notag
\end{align}
Unmarked quantities outside $K,J$ and their derivatives are at $\tau$.
Differentiate \eqref{eq:N} using $q_U$ and the variation of the drift
correction. In particular,
$J_p=-2K+2dK'$ and $J_q=2K-4dK'+d^2K''$ with $d=P_0(\tau)-q$.
For complex $s$ near an edge keep the integration line and correction
fixed. The separated denominators of Section~\ref{sec:analytic} give
analytic continuation there. For $A$ this agrees with using a line
at the new height of the first argument. Indeed deform the contour of
the second variable at fixed $\tau$ without meeting a pole in the
collar. The end segments give exactly the change $2\ii\Delta r K(m)$
by \eqref{eq:tails}. Thus $A\to\pm c$ at the two ends uniformly on a
small collar, and $A(-\overline\tau)=-\overline{A(\tau)}$, with conjugate
reflection to the lower collar.

\subsection{The inner line}\label{sec:inner}
Take $r=.06$, $\Delta=1/90$, $n=32/\Delta$, $b=68/\Delta$,
and $\tau_k=k\Delta+.06\ii$ for integer $k$. Use $i$ for the row
index and $\ii=\sqrt{-1}$ for the imaginary unit. Evaluate
\eqref{eq:der} for $|i|\le n$. In addition to the multiplication
$cXw/W$ and the endpoint terms, the derivative has integrand
\[
 -\big[w(\tau)K+w_0(\tau)K'q_U\big]\frac{W(v)}{W(\tau)h}
 -W(\tau)W(v)\frac{J_p U(\tau)+J_q q_U}{h^2}.
\]
Subtract the positive end limit times $\tanh u$, which leaves symmetric
integrals and sums unchanged. At relative heights $\pm.10$ this
integrand is analytic with $|q_U|\le1$, $|h|\ge.0099(\Omega_s+\Omega_u)$,
$|d|\le17$ and pole separation at least $.55$. Thus
$|K|\le2$, $|K'|\le4$, $|J_p|\le150$, $|J_q|\le4400$.
These give absolute bound $10^8$ and boundary $L^1$ bound $2\cdot10^{10}$
on either edge. For the latter split at $|u|=|s|+12$ and use the
exponential bounds for the drift and its derivative and
$\Omega_s/\Omega_u\le2\e^{-l}$ in the second term. The trapezoidal
error is $<2\cdot10^{-14}$.

Use nodes $v=\tau_k$, $|k|\le b$. At the omitted nodes $l\ge36$ the
$J$ part is bounded by $2\cdot10^4\e^{-l}$ since $|h|\ge.99\Omega_u$.
The subtracted drift is bounded by $10^8(1+|u|)\e^{-|u|}$ since
the tail estimates carry a factor $1/\Omega_s$. In fact
$(10^4+350\cdot10^5)/(\Omega_s\cos(.06))\le3\cdot10^7\e^{-|s|}$,
leaving room for the $\tanh$ term. Summing both tails with weight
$\Delta$ gives $<1.1\cdot10^{-11}$, so the total quadrature cost
before interpolation is $<2\cdot10^{-11}$.

\paragraph{Recovering the primitives.}
Set $g(s)=w(s+.06\ii)/W(s+.06\ii)$ and
$j(s)=\tanh(s+.06\ii)w(s+.06\ii)$. Both have modulus at most one
in $|\Ima s|\le a=.12$, and $g$ has $L^1$ norm at most $1.01$ on
each edge. Use residues as in Section~\ref{sec:residual} with the
factor $\exp(-50(z-s)^2)$. At real $s$ this gives interpolation
weights $\sinc((s-k\Delta)/\Delta)\exp(-50(s-k\Delta)^2)$ and error
at most
\[
 L_0=\frac{\e^{50a^2}\sqrt{\pi/50}}{\pi a\sinh(\pi a/\Delta)}
 <5.2\cdot10^{-15}
\]
for $j$ and $g$ pointwise. For $g$ the $L^1$ error is at most $1.01 L_0$
by integrating the contour bound over $s$. Use the same rectangle with
denominator $(z-s)\sin(\pi z/\Delta)$, vertical distance $a$,
$|\sin(\pi s/\Delta)|\le1$ and approach the edges from within.
Here $\int \e^{-b_0x^2}\dd x=\sqrt{\pi/b_0}$ for $b_0>0$ by squaring
and polar integration. Inserting $\e^{-\ii kx}$ gives the additional
factor $\e^{-k^2/(4b_0)}$ by differentiation and integration by parts,
which give derivative $-k/(2b_0)$ times the integral.

For integer $l$ put
\[
 S_l=\begin{cases}
 \displaystyle\int_0^l \sinc(x)\exp(-50\Delta^2 x^2)\dd x,& |l|<100,\\
 \sgn(l)/2,& |l|\ge100.
 \end{cases}
\]
We have $|S_l|\le.61$ by \texttt{finite.jl}. The replacement for
$|l|\ge100$ costs $<10^{-26}$ per weight. The Gaussian tail from
$100$ is bounded by $\exp(-50\Delta^2 100^2)/(10000\Delta^2)$.
For the integral to infinity use $\sinc(x)=\int_0^1\cos(\pi\lambda x)\dd\lambda$.
With $b_0=50\Delta^2$ the integral over $x\ge0$ is
$\sqrt{\pi/b_0}\int_0^1\exp(-\pi^2\lambda^2/(4b_0))\dd\lambda/2$
by Fubini. Extending to infinity gives $.5$ with error $<10^{-160}$
by inserting $\lambda$ on the tail.

Use subscripts for evaluation at $\tau_k$, for example $X_k=X(\tau_k)$.
For $|k|\le b$ take
\begin{align}
 \mu^*&=\frac\Delta2\sum_{|l|\le n}g(l\Delta),\qquad
 U_k^*=\Delta\sum_{|l|\le n} S_{k-l}g(l\Delta),\notag\\
 f_k^*&=X_k U_k^*-\Delta\sum_{|l|\le n}
        (S_{k-l}-S_{-l}) j(l\Delta).\label{eq:primdisc}
\end{align}
Indeed, the opposite limits of $U$ give
\[
 U(s+.06\ii)=\tfrac12\int_{\R}\sgn(s-t)g(t)\dd t,
 \qquad (XU-f)'=j\quad\text{on this line}.
\]
Thus $f_k^*$ approximates
$f(\tau_k)-f(\tau_0)+X_0 U(\tau_0)$, sufficient for differences.
Kernel summation and integration interchange by the sum of $L^1$ norms
for $g$ and uniform summability of translated Gaussians on finite
intervals for $j$.

For $\mu,U$ the errors are at most $2\cdot10^{-14}$, since $\Delta$
times the sum of the omitted absolute $g$ samples is at most
$1.28\e^{-32}$ and the integral errors cost at most $1.01 L_0/2$.
For $f^*$ divided by $W_k$ the error is at most $5\cdot10^{-14}$.
Indeed the integrated $j$ error costs $L_0|k\Delta|/|W_k|\le.22 L_0$.
The omitted $j$ samples contribute at most
\[
 1.22(|k\Delta|-32+100\Delta)_+/|W_k|<1.2\cdot10^{-14}.
\]
For $k>0$ only $l>n$ with $k-l>-100$ can contribute, numbering at
most $(k-n+100)_+$. Use $\max_{v\ge0} v\e^{-v}=1/\e$ and reflect for
negative $k$. Before omitting samples the replacement of the weights
in primitive differences costs $<10^{-22}$. For $|l|\le2b$ use the
per-weight bound and outside sum decreasing Gaussian tails since the
infinite limits match. This also covers the exponentially small
normalization error for $\mu$.

\paragraph{The matrix.}
Let $A_i,B_i,D_i,M_i$ be the quadrature versions of $A,B,C_0,M$
respectively, and $C_{ik}=\Delta C(i\Delta,k\Delta)$. Substituting
\eqref{eq:primdisc} into the quadrature gives the matrix of
\texttt{finite.jl},
\begin{align}
 \mathsf J_{il}&=A_i\delta_{il}
  +\frac{\Delta}{W_l}\left[(B_i+D_i X_i)S_{i-l}
       -\sum_{|k|\le b} C_{ik} X_k S_{k-l}+M_i/2\right]\notag\\
 &\hspace{12mm}+\frac{\Delta X_l}{W_l}
    \left[\sum_{|k|\le b} C_{ik} S_{k-l}-D_i S_{i-l}\right],
 \qquad |i|,|l|\le n .\label{eq:matrix}
\end{align}
Here $D_i=\sum_k C_{ik}$ cancels the additive constant. The summation
used to form the entries is, for any finite array $a$,
\[
 \sum_k a_k S_{k-l}
 =\sum_{p=-100}^{99}(S_{p+1}-S_p)
 \left(\tfrac12\sum_k a_k-\sum_{k\le l+p}a_k\right).
\]
Reflection gives $\mathsf J_{-i,-l}=-\overline{\mathsf J_{il}}$.
The maximum bounds for $|B_i|,|D_i W_i|,\sum_k|C_{ik}W_k|,|M_i|$
are $15,40,350,.2$ by Appendix~\ref{sec:arith}. Thus the primitive
replacement costs $<3\cdot10^{-11}$. That appendix also gives
$\norm{\mathsf J^{-1}}_\infty\le19000$ in maximum absolute row sum.
Hence
\[
 \max_{|i|\le n}|w(\tau_i)|\le19000(10^{-9}+5\cdot10^{-11})<.000020 .
\]

At these nodes $|U|\le.61\cdot1.02\cdot.000020+2\cdot10^{-14}$,
since $\Delta\sum_l |1/W_l|\le1.02$ by comparison with the integral
of $\sech$ and one extra mesh term. Between nodes $|g|\le.00016$
by the sinc bound. Indeed the sum of absolute Gaussian weights is
$\le1+\sqrt{\pi/50}/\Delta<24$, the samples of $g$ are bounded by
$.000020/(L\cos(.06))$, and beyond $n$ the factor $1/W$ already
has modulus $<10^{-13}$. Integrate from the nearer node and use the
exponential tails beyond the end nodes. We get
\begin{equation}\label{eq:eps}
 |U(s+.06\ii)|\le.000014,\qquad |U(s+.06\ii)|,|\mu|\le\eps=.000025 ,
\end{equation}
using $.61\cdot1.02\cdot.000020+2\cdot10^{-14}+.00016/180+
10^{-13}<.000014$.
\subsection{The outer line}\label{sec:outer}
Take $r=.18$, $\lambda=1/800$, $Z(s)=(\sech^2 s+.04)^{-1}$
and $\eps$ from \eqref{eq:eps}. In \eqref{eq:der} the coefficient
integrals use the full symmetric line. We will bound the terms
besides $ZA w$ in $Z\cL w$, treating the tails of the height term
separately. The distance between lines is $.12$. One integration
of $w/W$ across this distance gives the factor $.12$, and a second
integration gives $.12^2/2=.0072$. Define
\begin{align}
 \Gamma(s)=Z(s)\Big[&.12|B/W|+.0072\Big(|C_0|+\int_I |C|\dd u\Big)\notag\\
 &+\eps\Big(|B|+|M|+1.1\Big(|W C_0|+
          \int_I |C W(v)|\dd u\Big)\Big)\Big],
 \quad I=[-60-\lambda/2,60+\lambda/2].\label{eq:gamma}
\end{align}
For real $s$ this is the sum of the $\ell^1$ and $L^1$ norms of
the indicated components of an analytic vector, with $Z$ inside each
component. Define $\Gamma_g$ by replacing the two absolute integrals
by sums of weight $\lambda$ at $u=j\lambda+g$, $|j\lambda|\le60$.
Only those two components vary with $g$.

At $s=k\lambda$, $|s|\le32$, \texttt{rows.jl} and
Appendix~\ref{sec:arith} give, allowing $.0001$ to replace the finite
sums in $A,B,C_0$ by full integrals,
\begin{align}
 .176<|ZA|<.64,\qquad \Gamma_0<.39,\qquad |ZA|-\Gamma_0&>.052,\notag\\
 \Ima(ZA)>.097\quad(0\le s\le3),\qquad
 \Rea(ZA)&>.123\quad(3<s\le32).\label{eq:rows}
\end{align}
Successive $ZA$ differ by $<.0016$, giving real part $>.121$ also
at $3$. Use reflection at negative $s$.

For the integral allowances use the $.31$ pair of
Section~\ref{sec:analytic} at relative height $\pm.125$.
Then $|J_p|\le400$, $|J_q|\le25000$ by $|d|\le18.4$ and separation
$.32$. Apply the trapezoidal estimate to the analytic integrands,
subtracting the leading odd drift limit times $\tanh u$. The factor
$\exp(-200\pi)$ absorbs even a boundary $L^1$ bound of $10^{12}$.
On the actual lines for $l\ge28$ the subtracted drift integrand is
bounded by $10^4(1+l)\e^{-l}$, giving two omitted sums or integrals
of total cost $<5\cdot10^{-7}$. The $B,C,CW(\tau)$ integrands are
each bounded by $10^5\e^{-l}$ there, using $|h|\ge.99\Omega_u$,
$|W(\tau)/h|\le3\e^{-l}$, $|w_0/W(\tau)|\le112$, $|K'|\le2$
and \eqref{eq:der}. This suffices with $Z\le25$.

\paragraph{Interpolation before taking absolute values.}
For the two absolute integrals in \eqref{eq:gamma} we interpolate
the underlying analytic vectors. When either $s$ or $g$ varies by
imaginary part at most $.125$ with the other real, these vectors have
norm at most $3\cdot10^8$, and $|ZA|\le30000$. Indeed $|Z|\le25$
since $\Rea\sech^2s\ge0$. With $K_*=220000\cdot75$, the separation
and denominator estimates give
\[
 |C|\le K_*\frac{\Omega_u}{(\Omega_s+\Omega_u)^2},\quad
 |CW(v)|\le K_*,\quad |CW(\tau)|\le K_*\frac{\Omega_s\Omega_u}
 {(\Omega_s+\Omega_u)^2},\quad |B|\le400\cdot75\cdot8 ,
\]
where the $\Omega$ subscripts use real parts for complex parameters.
Here $650\cdot10/3+25000/.116<220000$. Thus $|C|\le2.8\cdot10^6$,
its full absolute integral is at most $1.65\cdot10^7$, and the
truncated integral or sum has length $<121$. Use \eqref{eq:measures}
and the drift bound, with real $u$ for $B,C_0$ when varying $s$,
and $|\tanh\tau|\le1$, $|W(\tau)|\ge.9L$ for $ZA$. Splitting at
$l=12$ also gives the crude boundary $L^1$ bound used above.

For grid $s$ and shifts $g=p\lambda$ with $p\in\mathbb Z$, $|g|\le1$, $\Gamma_g$ differs
from $\Gamma_0$ by $<.0001$. Only end cells move. There $l\ge27$,
$|C|\le10^5\e^{-l}$ and $C W(v)$ differs from
$\sigma_u(w_0/W) K'(m)$ by $<.001$ on substituting \eqref{eq:tails}
in \eqref{eq:der}. The absolute limiting values are equal at the two ends.

To interpolate at a real $x$, multiply the analytic vector by
$\exp(1-\cosh(8(z-x)))$. This factor equals one at $x$, has modulus
at most $\e$ in the strip of width $.125$ on each side, and is below
$10^{-500}$ at real distances at least one. For the $\Gamma$ vectors
let $M_*$ be the larger of $.5$ and the real supremum of the resulting
norm. Three lines gives the bound $M_*\exp(22|y|/.125)$ at height
$y$ since $\e\cdot3\cdot10^8/.5<\exp(22)$. Cauchy on circles of
radius $.25/22$ bounds the second derivative by
$2\e^2 M_*(22/.25)^2$. Thus linear interpolation costs $<.023M_*$.
If the sampled supremum is at most $.48$, then $M_*=.5$ and the
loss is $<.0115$. This uses just the triangle inequality after
interpolating the vector. For $ZA$ take the larger of $.7$ and the
real supremum, and use $13$ in place of $22$. The loss is then
$<.0056$ for sampled supremum $<.65$.

First interpolate in $g$ for $|g|\le\lambda/2$ at grid $s$.
Shifts by whole cells with $|g|\le1$ satisfy the bound $\Gamma_0+.0001$.
Beyond this range the distance to the center is at least $1-\lambda/2$
where the exponential factor suffices. Thus the sampled supremum is
$<.391$. Average the norm over $g$ on this cell to get
$\Gamma(s)\le\Gamma_0(s)+.012$ at grid $s$. Next interpolate
$\Gamma(s)$ on $|s|\le31$, with sampled supremum $<.403$.
For $ZA$ compare linear interpolation with the interpolated endpoint
magnitudes. Their loss is bounded by $.0016$ using successive differences.
The exponential factor at adjacent nodes is $>.9999$, costing $<.0001$
more. Consequently
\begin{equation}\label{eq:margin}
 |ZA|-\Gamma\ge.052-.012-.0115-.0056-.0016-.0001>.020
 \qquad(|s|\le31).
\end{equation}
The signs of \eqref{eq:rows} persist with loss $<.01$, including at $3$.

\paragraph{Exclusion of \eqref{eq:null}.}
Integrate $U'=w/W$ vertically from $.06$ to $.18$. Since $|W|$ decreases,
$|U(\tau)|\le\eps+.12/|W(\tau)|$. For the height integrate horizontally
at $.06$ then vertically, to obtain
\[
 |f(\tau)-f(.06\ii)|\le1.1\eps|W(\tau)|+.0072 .
\]
Indeed \eqref{eq:eps} bounds the horizontal integral and the vertical
part with $U$ frozen at its inner value by
$.000014(L\sinh|s|+.12\Omega_s)\le1.1\eps|W(\tau)|$.
The double integral costs at most $.12^2/2$ by monotonicity of $|W|$.
The bounds also hold at $v$.

For $|s|\le31$, the omitted tail of $Z C(f(v)-f(.06\ii))$ costs
$<.001$ by pairing. Use \eqref{eq:Utail} and the opposite leading
terms of $C W(v)$ whose remainders are bounded by
$10^7(1+l)\e^{-l}$ by \eqref{eq:der} and \eqref{eq:tails}, $l\ge29$.
Use $|C|\le10^5\e^{-l}$ for the remaining height error. Together
the two weighted tails cost at most
\[
 50\e^{-29}\big[10^7\eps\cdot31+10^5(5\cdot63+4)\big]<.001,
\]
allowing $|f(.06\ii)|\le4$. Thus \eqref{eq:der} and \eqref{eq:null}
give $|ZA w|\le\Gamma+.001+25\cdot10^{-9}$. By \eqref{eq:margin}
and $|ZA|<.7$ this gives a uniform upper bound strictly below one
for $|w|$. For $|s|\ge31$ use \eqref{eq:linfty}, reflection,
$|\mu|\le\eps$, $|2(K(m)+mK'(m))|\le2$ and $c>.025$, again
bounding $|w|$ uniformly below one. Conjugation gives the same bound
on the other edge, contradicting the strip maximum principle. We have proved
\begin{equation}\label{eq:lower}
 \norm{\cL w}>10^{-9}\qquad(\norm w=1,\ w\in\cX\text{ real on the axis}).
\end{equation}
\subsection{Surjectivity}\label{sec:index}
The boundary trace of $\cL-A\cdot$ on both edges is compact in
supremum norm. On bounded parts of the closed strip the functions
$U,f$ from the unit ball have bounded derivatives. Extract uniform
limits there and a limit of $\mu$ by Arzelà--Ascoli and a diagonal
sequence. For bounded $s$, $C$ is integrable, and $C W(v)$ has
opposite limits $\pm(w_0/W)K'(m)$ with remainders
$O((1+|u|)\e^{-|u|})$ uniformly there. Also $f(v)-\mu W(v)=O(1+|u|)$.
Thus pairing permits uniform truncation of the tails on bounded
intervals. At the ends \eqref{eq:linfty} and $A\to\pm c$ leave just
the fixed linear function of $\mu$ up to uniformly vanishing errors,
with the reflected signs at the other end. This proves compactness.

Multiplication by $\tanh\tau$ is an isomorphism from $\cX$ to $\cY$,
by division at the simple zero and the lower bound on its modulus away
from zero. On the upper collar $A/\tanh\tau$ has an analytic logarithm
tending to $\log c$ at both ends and real on $s=0$. To see this,
on $s\ge0$ choose the arguments of $A$ and $\tanh\tau$ continuously
from $\pi/2$ at zero. For $A$ use the upper half-plane through $s=3$
and then the right half-plane by \eqref{eq:rows}, the interpolation
bounds and the direct estimate after \eqref{eq:linfty}. For $\tanh\tau$
use the first quadrant. Both arguments tend to zero. The signs persist
on a small collar by compactness on bounded intervals and the uniform
limits. Reflect across the imaginary axis by conjugation. The branches
agree there and glue by local uniqueness of the normalized logarithm
from its power series. Use conjugation on the lower collar. Interpolate
the logarithm with $\log c$ using an even smooth cutoff in $\Ima\tau$,
one near the edges and zero off the collars. The resulting bounded
smooth $g$ is even and conjugation symmetric, and $\dbar g$ is supported
in a smaller interior strip and tends uniformly to zero at infinity.
Here $\dbar=(\partial_s+\ii\partial_r)/2$.

For real $-1\le\lambda\le1$ let $b_\lambda=\exp(\lambda g)$ and put
\[
 T_\lambda w=b_\lambda w-\mathcal S[(\dbar b_\lambda)w],\qquad
 \mathcal S\psi(\tau)=
 \iint_{|\Ima z|<\delta}\frac{\psi(z)}{\pi\sinh(\tau-z)}\dd A(z)
\]
with plane area measure. The kernel is locally integrable, decays
exponentially horizontally and has no other pole in the difference
strip. Thus $\mathcal S$ is bounded for the supremum norm. The output
is continuous to the edges by removing a small disk and applying
dominated convergence to the rest. Apply the Cauchy--Pompeiu formula
\cite[Theorem 4.6.3]{Lebl} to $b_\lambda w$ on a small closed disk
about any interior point. On this disk the kernel differs from
$1/(\pi(\tau-z))$ by a holomorphic kernel and the integral outside
is holomorphic on a smaller disk by uniform bounds. The formula thus
makes $T_\lambda w$ holomorphic. The kernel and $\dbar b_\lambda$ are
odd and conjugation symmetric, so $T_\lambda$ preserves $\cX$.

The subtracted operator is compact into the bounded continuous functions
of the closed strip by normal families \cite[Theorem 6.2.2]{Lebl}
on bounded parts of its interior support and the small uniform tail of
$\dbar b_\lambda$. The family is norm continuous in $\lambda$ by its
formula. Since $b_\lambda b_{-\lambda}=1$, both
$T_\lambda T_{-\lambda}-I$ and $T_{-\lambda}T_\lambda-I$ are compact,
by expanding the outer operator on the holomorphic result of the inner
one. Uniform limits remain in the analytic space.

We recall why a bounded operator $D$ with a two-sided inverse modulo
compact operators has a locally constant index. Write $BD=I+K$,
$DB=I+K'$ with $K,K'$ compact. On the kernel $K$ acts as $-I$, so
the kernel is finite dimensional. Indeed, in infinite dimension one can
successively choose unit vectors at distance $>1/2$ from the previous
finite span by normalizing a point minus a near-best approximant.
Finite-dimensional subspaces are closed by the positive minimum of the
norm on the Euclidean unit sphere in basis coordinates. Complement the
kernel by a bounded projection using Hahn--Banach on its coordinate
functionals. On the complement $D$ is bounded below, since otherwise
$BD=I+K$ gives a convergent subsequence of unit approximate null vectors,
impossible there. Thus the image is closed. In the quotient by the image
each unit-ball element has a representative of norm at most two and
equals the class of minus $K'$ applied to that representative. Hence
this quotient too is finite dimensional. Lift a quotient basis to
complement the image, a bounded splitting by finite dimension.
The invertible block from kernel complement to image stays invertible
under small changes by a geometric series. Elimination in its row and
column leaves a map from the original kernel to the original cokernel,
so the difference of kernel and cokernel dimensions is locally constant
by rank-nullity. It is constant along continuous paths of such operators.
The same inverse modulo compact operators works along any linear
compact perturbation.

Starting at $T_0=I$ gives index zero for $T_1$, hence for
$(\tanh\tau)T_1$. Its difference from $\cL$ has compact traces since
$b_1=A/\tanh\tau$ on the edges. It is therefore compact in the full
norm by the maximum principle on differences of outputs. Consequently
$\cL$ has index zero, and \eqref{eq:lower} gives an inverse on the
real spaces with norm at most $10^9$.

\begin{proof}[Proof of Proposition~\ref{prop:profile}]
On $\norm w\le10^{-16}$ consider $w\mapsto w-\cL^{-1}\cN(w_0+w)$.
The displacement at zero is at most $10^{-17}$ by \eqref{eq:res}.
The Lipschitz constant is at most $.42$ by \eqref{eq:second} and
the inverse bound. The map preserves this complete ball, and the
geometric bound on successive differences gives a fixed point.
Its slope $P(X(\tau))=P_0(\tau)+U(\tau)$ is odd and bounded with
positive right limit since $m>1.748$ and $|\mu|\le.56\cdot10^{-16}$.
The first physical derivative is $(w_0+w)/W^2$. Interior Cauchy
estimates on $w_0+w$, $W$ comparable to $1+|X|$ on the real line,
and further applications of $W^{-1}\partial_\tau$ give smoothness and
$O((1+|X|)^{-2})$ decay of every positive derivative. The real-axis
identity in Section~\ref{sec:operator} gives \eqref{eq:profile} since
$\cN(w_0+w)=0$. This supplies exactly the profile used in
Section~\ref{sec:local}.
\end{proof}
\appendix
\section{Finite inequalities and arithmetic error}\label{sec:arith}

The accompanying directory \texttt{inputs} contains the two decimal
files of Section~\ref{sec:coords} and six Julia sources including
\texttt{finite.jl}. Every finite decimal in the data denotes an exact
rational. The proof uses only these data and the inequalities below.
It requires no information about how the coefficients were found.

Use Julia 1.11.5 with ordinary binary64 round-to-nearest, gradual
underflow and MPFR 4.2.1 \cite{MPFR}, without fast-math. From
\texttt{inputs} run
\begin{verbatim}
julia --startup-file=no moments.jl
julia --startup-file=no checks.jl
julia --startup-file=no residual.jl
julia --startup-file=no rows.jl 800 32 60
julia --startup-file=no verifyinv.jl 90 32 68 1
\end{verbatim}
The programs include other sources by relative path. In addition to
the assertions use the following comparisons on the printed quantities.
The arithmetic assumptions concern the runtime, machine operations and
the specified MPFR operations. The nominal matrix inverse serves only
as a witness.

\begin{itemize}
\item \texttt{moments.jl} gives the four moment bounds in
\eqref{eq:table} at each width and the absolute endpoint coefficient
bounds at the end of Section~\ref{sec:residual}.
\item \texttt{checks.jl} gives the following thresholds for sampled
$Q$ in the order lower real part, upper absolute value and upper
absolute ratio of imaginary to real part. The first column is $100b$.
\[
 \begin{array}{c|rrr}
 18&1.749&7.964&.1818\\
 21&1.749&8.128&.2155\\
 31&1.749&9.015&.3438\\
 45&1.749&12.582&.6288
 \end{array}
\]
Allow $10^{-7}$ towards the weaker bounds in Section~\ref{sec:moments}.
\item \texttt{residual.jl} gives a final running maximum below
$3.70\cdot10^{-57}$.
\item Use the cumulative bounds on the final line $s=32$ of
\texttt{rows.jl}. The printed $A$ bounds for $|ZA|$ are $.17686$
from below and $.6394$ from above. In particular the reported upper
value satisfies
\[
 0.6393352510437001+10^{-8}<0.6394,\qquad 0.6394+0.0001<0.64 ,
\]
including the scalar and full-integral allowances in turn.
The printed $G$ gives an upper bound of $.38919$ for $\Gamma_0$
in \eqref{eq:rows}. The margin lower bound is $.05253$, the two sign
lower bounds are $.09798$ and $.12369$, and the difference upper
bound is $.00138$.
\item \texttt{verifyinv.jl} gives the four coefficient bounds after
\eqref{eq:matrix} and the inverse test below. Its last parameter is one
so that every row is checked.
\end{itemize}

Elementary inequalities for constants throughout can be checked by
series. For example $3.1415926535<\pi<3.1415926536$ follows from
the alternating series through degree $19$ in
$16\arctan(1/5)-4\arctan(1/239)$, using tangent addition and range.
For exponential and trigonometric functions halve to arguments of
magnitude at most one, use order $40$ with error at most $3/41!$
and double back.

\subsection{Real arithmetic at higher precision}
At $p$ bits directly rounded real operations and decimal conversion
have relative error at most $2^{-p}$ on nonzero results in range.
We use MPFR rounding to nearest for addition, subtraction, multiplication,
division, integer powers, $\exp,\log$, the trigonometric and hyperbolic
functions used, $\arctan,\pi$ and numeric conversions. The exponent
range is ample. Nonzero input data have magnitude above $10^{-120}$
and even the smallest positive Taylor coefficients for the weights
exceed $10^{-6000}$ by the product formulas. Exact zeros require no
relative allowance. The local arithmetic of \texttt{Base} in
\texttt{residual.jl} uses the same library and the four explicitly
called arithmetic operations use rounding selector zero.

In \texttt{moments.jl}, $p=512$. The positive sums have at most
$960$ terms with exponential arguments of magnitude below $110$.
The small integer powers, products and sums cost $<10^{-140}$ relative
to the corresponding absolute sums. The argument error in $\exp$
is at most $220\cdot2^{-512}$ including division. The signed endpoint
sums use $(-1)^j$ with an additional common sign $(-1)^k$ for order
$2k$, immaterial to the magnitude. The absolute sums are $<10^{11}$,
leaving more than $100$ decimal places of absolute accuracy.

\paragraph{The velocity samples.}
In \texttt{residual.jl} take $p=384$, $u_*=3\cdot10^{-116}$.
Here $t$ is the real strip coordinate $\tau$ of Section~\ref{sec:coords}.
For $0\le t\le235$ the argument error is at most $235u_*$.
Thus $\cosh,\sinh,W,X$ have absolute error $\le10^4 u_*\cosh t$,
and $\tanh t,\tanh(t/8),\sech(t/8),\log\cosh t$ have error
$\le10^4u_*$.

The computed pair \texttt{(co,si)} differs in Euclidean
norm from $(\cos(2z),\sin(2z))$ by at most $10^6 u_*$. Each update
is a rotation plus error at most $2\cdot10^6 u_*$ times the current
norm. Induction gives error at most $3\cdot10^9 u_*$ in each pair
through $960$. As $\sum|a_j|<100$ and $\sum j|a_j|<10^3$
(use the factor four in the $.18$ first moment), input conversion
and $960$ additions give absolute errors $<10^{13} u_*$ in
\texttt{h} and \texttt{q} of \texttt{values}. These variables represent
\[
 \texttt{h}=\cH(t),\quad \texttt{q}=-\sum_{j=1}^{960}j a_j\sin(2jz(t)),
 \quad \cH'(t)=\tfrac14\sech(t/8)\,\texttt{q}.
\]
The routine uses \texttt{d} for $D$ and returns \texttt{p} and
\texttt{f} for $P_0(t)$ and $F(t)$ of Section~\ref{sec:coords}.

Substitution in the formulas for the slope and height gives errors bounded by $10^{15}u_*$ in \texttt{p}
and $10^{15}u_*\Omega_t$ in \texttt{f}, using $|\texttt{d}|<34$.
More sharply the bounds are $10^6u_*+10^{14}u_*/\Omega_t$ and
$10^6u_*\Omega_t+10^{14}u_*$ respectively. Indeed use
$|\delta X|,|\delta W|\le500u_*\Omega_t$ from $|\delta t|\le235u_*$
and differentiation, $|\delta\tanh|\le240u_*$,
$|\delta\log\cosh|\le500u_*$, $|\delta\texttt{d}|\le10^4u_*$
and the bounds on \texttt{h}, \texttt{q} in the final formulas.
Here $\delta$ denotes arithmetic error. Thus the error in
$c(XP_0-F)$ for $t\le100$ is $<10^{-63}$.

At a staggered pair $x=X(s)$, $y=X(v)$, both $|x\pm y|$ are
at least $.002(\Omega_s+\Omega_v)$ since the ratio for the difference
is $|\tanh((s-v)/2)|$ with $|s-v|\ge1/208$. In the reference term
$y\ge.004\Omega_v$. In the product formula of \texttt{evaluation}
the errors in the separation and height difference divided by
$\Omega_s+\Omega_v$ are $<10^5u_*$ and $<10^{16}u_*$, respectively,
with both scaled inputs of magnitude $<10$. Each scaled square-sum
denominator is at least $4\cdot10^{-6}$ with error $\le10^{18}u_*$.
Scaled numerators have magnitude $\le100$ and error $\le10^{18}u_*$.
Division and multiplication by the Jacobian \texttt{V}, equal to
$W(v)$, give error $\le10^{33}u_*$ per term including the reference term,
with magnitudes $<10^9$. The division by $104$ after summation
applies the mesh width. For fewer than $25000$ additions, final
division and subtraction, the total sample error is $<10^{-61}$.
The printed maximum is rounded much more finely than this comparison.

\paragraph{Weights and conversion.}
In \texttt{weights} of \texttt{finite.jl}, $p=1536$. For $0\le l<100$
integrate the Taylor polynomial through degree $1680$ of
$\sinc(x)\exp(-50x^2/90^2)$ to $l$. On the circle of radius $200$
its generating function has modulus at most $\exp(876)$ by the cosine
average, so the integrated error is at most
$200\exp(876)2^{-1681}<10^{-115}$. Positive coefficient convolutions
and Horner evaluation with alternating signs incur $<10^{-440}$ times
the sum of absolute terms, bounded by
$100\exp(\pi\cdot100+50\cdot100^2/90^2)$. Each product has fewer
than $10^5$ roundings along a path including $\pi$ and the coefficients.
Conversion by \texttt{rd} covers both errors.

For the mesh, inputs and elementary data of \texttt{hyperbolic} in
\texttt{checks.jl}, $p=256$. The real arguments have magnitude at most
$68$. The initial hyperbolic functions use real products.
Here $C=\cosh(s+\ii y)$ in \texttt{hyperbolic} has positive real
part $\cosh s\cos y$ at the indicated heights. Thus $\log C$ uses $(\log(|C|^2)/2,\arctan(\Ima C/\Rea C))$.
Accumulated absolute errors before binary64 conversion are bounded by
$10^{-68}$ times one plus the modulus. This applies also to $Z$ computed
from the real cosh. The conversion is covered by $4\cdot10^{-16}$ times
the resulting modulus plus $10^{-65}$ as in \texttt{rd}.
\subsection{Complex disks and the matrix test}
Each disk stores a binary64 complex center $z$ and a nonnegative
upper bound $r$ on the Euclidean radius. Dyadic constants in the
exact constructor, including the small integers, are exactly
representable. Use unit roundoff $e_*=2^{-53}$ and absolute error
at most $10^{-320}$ in place of the relative model for subnormals
(least positive subnormal $2^{-1074}$). The function \texttt{sizez}
uses two squares, a sum and a square root, costing at most $4e_*$
relative plus $10^{-160}$ absolute. The finite tests have no overflow,
as the evaluated bounds are finite and recurrence operands are also
bounded directly by the coefficient and coordinate estimates.

For addition the center error is at most $2e_*$ times its computed
size plus $10^{-315}$. For multiplication two products per component
and the sum cost at most $5e_*|z_1||z_2|+10^{-315}$ by Cauchy--Schwarz.
Add $|z_1|r_2+|z_2|r_1+r_1r_2$. For reciprocals the checked interval
for the computed square sum $b$ excludes underflow there and verifies
$2r<\sqrt b$. The computed denominator and two real divisions cost
$<6e_*/|z|+10^{-315}$ in absolute error. Disk variation is at most
$r/(|z|(|z|-r))$.

The positive radius formulas use larger constants, inflation
$1.00000000000002$ (more than $150e_*$ above one) and an absolute
guard at least $10^{-145}$. In reciprocation the computed $\sqrt b$
in the subtraction loses at most $15e_*$ relatively since $r$ is less
than half. Other radius sums and products require fewer than $30$
rounding factors including \texttt{sizez}. If the $10^{-160}$ guard
matters for a tiny product center operand, the additive guard covers
the term with the other center. Inflation of $r_1 r_2$ covers the
factor multiplying the other radius since each non-exact input or
output has radius at least $10^{-145}$. The only tiny exact center is
zero. For \texttt{low}, negative subtraction in
$\texttt{sizez}/\texttt{bump}-r$ permits the lower bound zero,
and otherwise the subtraction error is at most $2e_*\texttt{sizez}$
before the absolute guard. The guards similarly cover upper absolute
values. Negation and conjugation are exact.

In \texttt{checks.jl} the extra quotients and bounds have error
$<10^{-8}$ since denominators exceed $1.74$ and operands have size
below $20$. Positive sums in \texttt{rows.jl}, \texttt{finite.jl} and
\texttt{verifyinv.jl} have fewer than $10^5$ terms. Allow $10^{-8}$
relative, or absolute on quantities at most one, for scalar arithmetic
between norms including uninflated final comparisons. Subtractions
in printed margins cost absolute errors $<10^{-8}$. In particular
the center matrix $\mathsf J_c$ has norm $<13$ and the row norm of
its enclosure error is $<10^{-6}$, with radius sum $<2.47\cdot10^{-7}$.

Let $Q$ be the stored nominal inverse. The routine \texttt{product!}
recomputes every row of $Q\mathsf J_c$ using ordinary complex products
in sums of length $5761$, with vectorization over independent rows.
Each real dot product has $2\cdot5761$ scalar products and at most
as many additions, possibly fused. The error in the residual maximum
absolute row sum is bounded by
\[
 10^{-10}(1+\norm Q_\infty\norm{\mathsf J_c}_\infty).
\]
Indeed expand each term with at most $24000$ roundings along a path,
a factor at most two for absolute real and imaginary sums and allowance
for identity subtraction and row summation. Both norm tests check
finiteness. The row norm of $Q$ is $<18000$ and the computed residual
is $<.001$ (about $14857.4$ and $5.71\cdot10^{-12}$, respectively).
It follows that
\[
 \norm{I-Q\mathsf J}_\infty<.001+.000024+.018<.020,\qquad
 \norm{\mathsf J^{-1}}_\infty<19000
\]
by the geometric series and finite dimension. This bound is independent
of the accuracy of the nominal inversion algorithm.

\paragraph{AI assistance.}
OpenAI Codex developed the argument, wrote and ran the verification
programs, drafted the manuscript and checked the mathematics.
\end{document}